\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{195969}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Packing against deletions},pdfauthor={Jaden Wong},pdfsubject={Twenty studies of five-point permutation patterns}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Enumerative combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Packing against deletions\par}
\vspace{.55em}
\noindent{\Large Twenty studies of five-point permutation patterns\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A05}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}We compute the largest number of occurrences of each of twenty five-point patterns that can be guaranteed after one or two arbitrary deletions from a permutation of length at most eleven. At length eleven, for fifteen of the twenty targets, every host maximizing the initial count can lose all its copies to two deletions. The robust optimum is positive in every case. We give witnesses, conditional optima by position and descent count, and exact guarantees for uniform block constructions at every block size at least two. A finite difference comparison certifies a worst pair in a single block at every scale. The finite upper bounds use exhaustive computation.\end{abstract}
\section{An adversary who sees the permutation}
Fix a permutation $\tau$ of length five. An occurrence in a permutation $p$ is an increasing sequence of five positions whose values have ranks $\tau$ in the order read. Positions need not be consecutive. We use $A$ for ten and $B$ for eleven in host words.

Write $C(p)$ for the number of occurrences. For $D$ a set of positions, write $p-D$ for the remaining sequence standardized by replacing each value with its rank. Define
\[
 R_j(p)=\min_{|D|=j} C(p-D),\qquad
 M_j(n)=\max_{p\in S_n} R_j(p).
\]
Here $0\le j\le n$, and a sequence of fewer than five entries has score zero. The order of play matters. The host chooses one permutation, and the adversary sees it before choosing the deletions. Every surviving occurrence was present originally. Thus allowing at most $j$ deletions gives the same answer.

\begin{thm}\label{finite}
At length eleven the following maxima hold. In the table $B$ is the greatest two-deletion guarantee among hosts attaining $M_0$. The final column gives the number of hosts attaining $M_2$. The page references lead to the individual studies.
\end{thm}
\begin{center}\small\begin{tabular}{rrrrrrr}\toprule
Target & $M_0$ & $M_1$ & $M_2$ & $B$ & Number & Page\\\midrule
12453 & 126 & 60 & 23 & 0 & 1 & \pageref{t12453}\\
12543 & 210 & 105 & 40 & 35 & 1 & \pageref{t12543}\\
13254 & 120 & 63 & 25 & 25 & 1 & \pageref{t13254}\\
13425 & 80 & 40 & 8 & 0 & 9 & \pageref{t13425}\\
13452 & 140 & 70 & 16 & 0 & 8 & \pageref{t13452}\\
13524 & 61 & 29 & 8 & 8 & 6 & \pageref{t13524}\\
13542 & 88 & 42 & 12 & 12 & 12 & \pageref{t13542}\\
14325 & 140 & 70 & 9 & 0 & 36 & \pageref{t14325}\\
14352 & 80 & 40 & 5 & 0 & 14 & \pageref{t14352}\\
14523 & 120 & 60 & 18 & 0 & 6 & \pageref{t14523}\\
14532 & 120 & 60 & 18 & 0 & 6 & \pageref{t14532}\\
15342 & 84 & 42 & 9 & 0 & 30 & \pageref{t15342}\\
15432 & 252 & 126 & 45 & 0 & 6 & \pageref{t15432}\\
21354 & 120 & 60 & 19 & 0 & 2 & \pageref{t21354}\\
21453 & 120 & 60 & 19 & 0 & 1 & \pageref{t21453}\\
21543 & 210 & 105 & 40 & 35 & 1 & \pageref{t21543}\\
23514 & 80 & 40 & 6 & 0 & 47 & \pageref{t23514}\\
24153 & 53 & 24 & 5 & 0 & 21 & \pageref{t24153}\\
24513 & 82 & 40 & 11 & 0 & 2 & \pageref{t24513}\\
25314 & 48 & 24 & 4 & 0 & 6 & \pageref{t25314}\\
\bottomrule\end{tabular}\end{center}
For fifteen targets $B=0$. In these cases two carefully chosen positions meet every occurrence in every ordinary maximizer. In contrast $M_2$ is always positive. For example $15432$ starts with a possible 252 copies, all of which can be destroyed in an ordinary maximizer. A different host guarantees 45.

The ranking can even reverse across targets. Pattern $14325$ has a larger initial maximum than $13254$ by twenty, but its two-deletion maximum is smaller by sixteen. For another contrast, $13425$, $14352$ and $23514$ share initial maximum 80 and have distinct guarantees of eight, five and six. These comparisons concern the specific orders and target classes tabulated. We make no claim of historical priority.
\lead{Background}
The ordinary extremal question is the packing problem of \href{https://doi.org/10.37236/1622}{Albert, Atkinson, Handley, Holton and Stromquist}. \href{https://arxiv.org/abs/math/0409244}{Burstein and H\"ast\"o} study packing for sets of patterns. Counting distinct long patterns after deletion, as in \href{https://arxiv.org/abs/1211.7117}{Homberger}, retains different information from counting surviving occurrences of one specified pattern. The random-host perspective of \href{https://arxiv.org/abs/1312.3955}{Janson, Nakamura and Zeilberger} is useful for checks on averages. Here the deletions are chosen against the host.

Reversing the position order, complementing every value and inverting a permutation all act by symmetries of its plot. Each takes selected points to selected points and deletion sets to deletion sets. Applying the same operation to the target therefore preserves the full unconstrained optimization problem, including the number of optimal hosts. For inversion, deleting a position in the original plot means deleting the corresponding value position after reflection. This bijection depends on the host. A condition on the position of the maximum need not be preserved by this correspondence.

A contiguous interval of positions with consecutive ranks is a possible block of an occurrence lying within a single inflated entry. For a monotone block the consecutive ranks must also be monotone. To lift a four-point occurrence by drawing two entries from one block, the two positions inside the block must be adjacent in the target and their ranks consecutive. Contract such a pair and standardize. The resulting four-point word must be the pattern of the four supporting blocks. Conversely these conditions suffice if the internal order agrees with the sign of the pair. This argument will extend to arbitrary block multiplicities.

Let $a_i$ be the number of occurrences using position $i$, and $a_{ih}$ the number using both $i$ and $h$. Counting once for every marked position or pair gives
\[
 \sum_i a_i=5C,\qquad \sum_{i<h}a_{ih}=10C .
\]

The complete loss from erasing $i,h$ is $a_i+a_h-a_{ih}$ by inclusion and exclusion.

\section{Upper bounds by deletion}

\begin{lem}\label{ave}
For $n\ge5$ and $0\le j\le n$,
\[
       \binom nj R_j(p)\le \binom{n-5}j C(p).
\]
Equality holds exactly when every deletion set of size $j$ leaves the same count. Use zero for binomial coefficients above the upper index.
\end{lem}
\begin{proof}
Sum $C(p-D)$ over the deletion sets. Reversing the summation gives one contribution per occurrence and per choice of $j$ positions in its complement. The minimum is at most the average and agrees precisely for constant data.
\end{proof}

\begin{prop}\label{rec}
For $n>5$ the complete scoring recurrence is
\begin{align*}
 C(p)&=\frac{\sum_i C(p-\{i\})}{n-5},\\
 R_j(p)&=\min_i R_{j-1}(p-\{i\}) \quad(j=1,2).
\end{align*}
\end{prop}
\begin{proof}
Use the double count in Lemma~\ref{ave} with $j=1$ for the equality in the numerator. For the second line, first choose one deleted entry, then choose the remaining deletions in the shortened word. Every deletion set is represented, and its possible orders of removal leave the same standardized sequence. Taking successive minima gives the formula.
\end{proof}

Initialize the three scores on five points by the indicator of equality with $\tau$ and two zeros. At a new length the recurrence uses only the first two scores at the preceding length. In particular there is no need to store the three scores for every length simultaneously.

\begin{proof}[Computational proof of Theorem~\ref{finite}]
At each length enumerate the permutations of the ordered alphabet in lexicographic order, beginning at the increasing permutation. The successor operation finds the last adjacent ascent, exchanges its lower endpoint with the smallest greater entry in the decreasing suffix, and reverses the remaining suffix. This advances to the least larger word and stops only at the decreasing permutation. It visits each permutation once.

To locate a shorter card in the preceding array, read the rank of each entry among the unused symbols, counting from zero. At a step with $m$ symbols left and digit $d$, replace the accumulator $z$ by $mz+d$, starting at zero. Each smaller choice skips $(m-1)!$ words, so expansion gives the zero-based lexicographic index. The omitted value is removed from the alphabet before computing the digits.

By Proposition~\ref{rec}, all entries computed in this order are correct by induction on length. Group the results by $C$, keeping a running maximum and the number attaining it separately for each deletion budget. On strict improvement reset the multiplicity to one. On equality add one. The final length has $11!=39\,916\,800$ words. Each row of the comparison table comes from taking the largest scores across groups and summing their multiplicities at ties. The final count group gives $B$ directly.
\end{proof}

The division in the first recurrence is exact. Up to length eleven an ordinary count never exceeds $\binom{11}5=462$, and the numerator never exceeds $6\cdot462=2772$. These bounds justify the unsigned 16-bit intermediate counts in the original enumeration. The running multiplicities fit signed 32-bit integers. The reference implementation uses Python integers for the arithmetic.

\section{What initial abundance buys}

For an attainable count $m$ put
\[
 b_j(m)=\max\{R_j(p):p\in S_{11},\ C(p)=m\}.
\]
A host designer might require a floor on the initial count while seeking the best insurance against deletions. For a floor $h$, the answer is the suffix maximum $\max_{m\ge h} b_j(m)$. Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. Each study lists its two-deletion records.

For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count.

\section{A construction at arbitrary scale}

Take a word $q$ of length eleven and replace each entry by an interval of $m$ consecutive values. Put the intervals in the relative order of the entries of $q$ and read each interval either increasingly throughout the construction or decreasingly throughout. Denote the common sign by $\epsilon$. In particular the external order and the internal order are prescribed separately.

A template is a nondecreasing list of five block indices. For repeated indices compare entries by the internal sign, and for unequal indices compare the corresponding entries of $q$. Retain precisely the templates with order type $\tau$. If $e_i$ counts the uses of block $i$ and $z_i$ positions remain in that block, define
\[
        F_{q,\epsilon}(z)=\sum_{e\text{ retained}}\prod_{i=1}^{11}
                                           \binom{z_i}{e_i}.
\]
\begin{thm}\label{block}
The best guaranteed count in this fixed construction after $j$ deletions equals
\[
 \min\left\{F_{q,\epsilon}(m\mathbf1-d):
         0\le d_i\le m,\quad d_i\in\mathbb Z,\quad\sum_i d_i=j\right\}.
\]
\end{thm}
\begin{proof}
Every subsequence has a unique nondecreasing list of block indices. Once these have been fixed, the surviving values chosen within each block have the prescribed order, so only their number matters. Choices in different blocks are independent. This proves the product, and summation over the distinct lists counts each occurrence exactly once. Every feasible vector of deletions can be realized by erasing the given numbers of positions from the corresponding blocks.
\end{proof}

For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. Each template table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

A heading such as $2111$ means that the positive multiplicities, sorted decreasingly, are $2,1,1,1$. For equal untouched loads $m$ its contribution is the table entry times $\binom m2 m^3$. For unequal loads the locations of the repeated indices matter. The checker generates the templates in the order of combinations with repetition, so it retains those locations.

\lead{Selecting a base}
For each row compute
\[
        L(q,\epsilon)=\sum_{e\text{ retained}}
                                 \frac{120}{\prod_i e_i!}.
\]

Write $L$ for the largest value in each study. Each row value is 120 times the coefficient of $m^5$ in the untouched polynomial. The all-distinct column alone contributes $120C(q)$.

After fixing the two blocks hit by the attack, every term of the template sum is a product of binomial polynomials of total degree five. For its sum $f$ form the forward differences $\Delta f(m)=f(m+1)-f(m)$. The six numbers $\Delta^j f(2)$ determine $f$ since the basis $\binom{m-2}j$ has unit diagonal on evaluation at $m=2,\ldots,7$, and forward difference lowers the bottom index by one. Thus comparison coefficient by coefficient in this basis suffices for comparison at every integer $m\ge2$.

In each of the twenty studies, all differences are nonnegative and the stated attack gives the zero row. This proves all twenty formulas for the indicated constructions. To reproduce the finite comparison, loop through all $i\le j$ in $[1,11]$, decrement these two block loads with repetition, and evaluate the template sum for the six successive sizes. Subtract adjacent values repeatedly, recording the first value at each level.

\section{Density after a small fraction of erasures}

Write $\delta_\tau$ for the limiting ordinary packing density. For completeness, if $5\le h\le n$, choose an $h$-point subsequence uniformly in an ordinary maximizing host. Each occurrence survives with probability $\binom h5/\binom n5$. Consequently
\[
      \frac{M_0(n)}{\binom n5}\le\frac{M_0(h)}{\binom h5}.
\]
The bounded nonincreasing ratio has a limit. The calculation at eleven gives an upper bound on this limit.

\begin{cor}
If $j(n)$ is a nonnegative integer with $j(n)=o(n)$, then
\[
 \lim_{n\to\infty}\frac{M_{j(n)}(n)}{\binom n5}
           =\delta_\tau,\qquad
       L/11^5\le\delta_\tau\le M_0(11)/462 .
\]
\end{cor}
\begin{proof}
A deleted entry destroys at most $\binom{n-1}4$ original occurrences. Using an ordinary maximizing host gives a loss of at most $5j(n)/n$ after normalization. The ordinary maximum is also an upper bound, proving convergence. For the lower bound specialize Theorem~\ref{block} to no deletions. The leading term of the best displayed construction is $L m^5/120$, whereas $\binom{11m}5$ has leading term $11^5m^5/120$. Take the subsequence of lengths $11m$. The upper endpoint is $M_0(11)/\binom{11}5$.
\end{proof}
These are bounds from the displayed constructions and the finite census. No assertion is made that the interval improves the best known bounds for the ordinary density.

\lead{A quantitative extension}
If $j\le m$, every block retains at least $m-j$ positions. By monotonicity of the binomial products the answer is at least the untouched count for block size $m-j$. For $j=\lfloor\alpha m\rfloor$ with $0\le\alpha\le1$ the lower limit, normalized by $\binom{11m}5$, is therefore at least $(L/11^5)(1-\alpha)^5$. This comparison pays for the worst depletion in every block simultaneously. The finite minimization above uses the shared budget and can be much sharper.

\section{Checks and reproducibility}

Two global identities check each length in the enumeration. The number of words across count classes must be $n!$. The total number of occurrences across all words must be $n!\binom n5/120$, since each five-position choice displays each of the 120 rank orders equally often. At length eleven the second sum is 153679680. Both checks are enforced at each length.

The combined file \texttt{anc/scores.tsv} has one row per group. Its first fields are the target, host size, grouping letter and key. For F the key is initial count. It is followed by the group size and two triples (best score, multiplicity, first witness), for budgets one and two. For D and P the keys are descent count and zero-based maximum position. Each is followed by three triples, starting at budget zero.

The original census evaluated all twenty targets together using a C++ implementation of Proposition~\ref{rec}. The independent Python implementation \texttt{recount.py} reproduces the rows separately for each target. Run it with an argument of 11 for the full enumeration. Its default cap is eight, since the pure Python full run is expensive. The two implementations were compared through eight. Run the scripts in \texttt{anc/} with Python 3.10 or later. Each loops over the twenty targets. The additional checker \texttt{check.py} tests all the supplied winning examples directly by subsequences, verifies the two global identities and checks all initial-count groups through eight by direct enumeration. It also checks the inflated counts at block size two by a direct search on 22 entries.

Each namespace of the combined Lean file was checked twice with trust level zero and warnings treated as errors. It derives the two integer upper bounds from their incidence inequalities and proves the subtraction identity used in the loss table. For $p$ in each two-deletion certificate at order $11$ it checks all 55 supplied triples $(a_i,a_h,a_{ih})$ against the claimed minimum, verifying both the lower bound and attainment in that table. The construction of the triples from the permutation, the census, and the general combinatorial proofs are outside Lean. The upper bounds in Theorem~\ref{finite} rely on the exhaustive calculation.

\lead{Provenance}
Jaden Wong directed the project. OpenAI Codex prepared the research, manuscript, formal lemmas and computations. No human mathematical review is claimed.

\clearpage\section{Pattern 12453}\label{t12453}\markright{\normalfont\small\color{ink}Pattern 12453\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $12453$ at length eleven,
\[
       (M_0,M_1,M_2)=(126,60,23).
\]
The unique optimizer of $M_2$ has initial count 114. It is attained by $123479AB685$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 12 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 23.

The symmetry class is
\[
 12453,\quad 12534,\quad 23145,\quad 31245,\quad 35421,\quad 43521,\quad 54132,\quad 54213 .
\]

The maximal consecutive monotone runs with consecutive ranks are $12$, $45$, $3$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $12$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 1342\\
2 & 2 & 1342\\
3 & 4 & 1243\\
4 & 5 & 1243\\
5 & 3 & 1234\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,5,6,9 of the permutation $123479AB685$ have values 1,2,7,9,6. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=123479AB685$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{accent}\circle*{8}}\put(67,52){\color{black!50}\circle*{4}}\put(87,65){\color{black!50}\circle*{4}}\put(107,104){\color{accent}\circle*{8}}\put(127,130){\color{accent}\circle*{8}}\put(147,143){\color{black!50}\circle*{4}}\put(167,156){\color{black!50}\circle*{4}}\put(187,91){\color{accent}\circle*{8}}\put(207,117){\color{black!50}\circle*{4}}\put(227,78){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & 4 & 7 & 9 & A & B & 6 & 8 & 5\\
$a_i$ & 54 & 54 & 54 & 54 & 54 & 56 & 56 & 56 & 42 & 42 & 48\\
Left & 60 & 60 & 60 & 60 & 60 & 58 & 58 & 58 & 72 & 72 & 66\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 684. The worst single deletion leaves 58 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 23 & 23 & 23 & 30 & 30 & 30 & 30 & 39 & 36 & 36\\
2 &  & 23 & 23 & 30 & 30 & 30 & 30 & 39 & 36 & 36\\
3 &  &  & 23 & 30 & 30 & 30 & 30 & 39 & 36 & 36\\
4 &  &  &  & 30 & 30 & 30 & 30 & 39 & 36 & 36\\
5 &  &  &  &  & 24 & 24 & 24 & 36 & 36 & 36\\
6 &  &  &  &  &  & 24 & 24 & 34 & 36 & 28\\
7 &  &  &  &  &  &  & 24 & 34 & 36 & 28\\
8 &  &  &  &  &  &  &  & 34 & 36 & 28\\
9 &  &  &  &  &  &  &  &  & 36 & 30\\
10 &  &  &  &  &  &  &  &  &  & 36\\\bottomrule\end{tabular}\end{center}
The least entry is 23, attained by 6 pairs. For example deleting positions 1 and 2 kills 54 and 54 copies respectively, with 17 counted in both lists. Thus
\[
                114-54-54+17=23 .
\]
The pair array has sum 1710. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 114/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(23,6)$\quad $(24,6)$\quad $(28,3)$\quad $(30,17)$\\$(34,3)$\quad $(36,16)$\quad $(39,4)$\end{center}
The variance is $3090/121$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 126/11\rfloor=68$ and $\lfloor15\cdot 126/55\rfloor=34$ once the ordinary maximum has been computed. The respective differences from the true optima are 8 and 11. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 2 & 0 & 720 & 0 & 720\\
7 & 9 & 1 & 1 & 2 & 0 & 5040\\
8 & 18 & 5 & 6 & 3 & 0 & 40320\\
9 & 39 & 1 & 16 & 1 & 1 & 7\\
10 & 72 & 3 & 36 & 2 & 7 & 1\\
11 & 126 & 1 & 60 & 6 & 23 & 1\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 12453 & 12453 & 12453\\
6 & 123564 & 123564 & 123564\\
7 & 1235674 & 1246753 & 1235674\\
8 & 12357864 & 12357864 & 12346785\\
9 & 123578964 & 123578964 & 123689574\\
10 & 1234789A56 & 1234789A56 & 123579A864\\
11 & 1234689AB75 & 1234689AB75 & 123479AB685\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
126 & 0 & 1 & 1234689AB75\\
114 & 23 & 1 & 123479AB685\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 114 the guarantee is 23. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
102 & 28 & 51 & 5 & 18 & 1 & 123569AB874\\
103 & 1 & 44 & 1 & 12 & 1 & 123468AB957\\
104 & 7 & 50 & 7 & 10 & 1 & 123469A8B75\\
105 & 15 & 51 & 2 & 18 & 1 & 123569AB784\\
106 & 2 & 54 & 2 & 10 & 2 & 123479A8B56\\
108 & 29 & 54 & 21 & 18 & 7 & 123469AB875\\
109 & 4 & 50 & 4 & 15 & 1 & 123468AB975\\
110 & 3 & 50 & 3 & 0 & 3 & 1234689BA75\\
111 & 5 & 58 & 2 & 16 & 1 & 123579AB864\\
114 & 5 & 58 & 1 & 23 & 1 & 123479AB685\\
115 & 1 & 45 & 1 & 0 & 1 & 1234579AB86\\
117 & 1 & 45 & 1 & 0 & 1 & 1234679AB85\\
120 & 5 & 60 & 5 & 0 & 5 & 1234589AB67\\
126 & 1 & 60 & 1 & 0 & 1 & 1234689AB75\\\bottomrule\end{tabular}\end{center}
There are 116 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 72 & 36 & 7 & 1 & B123579A864\\
2 & 72 & 36 & 7 & 1 & 1B23579A864\\
3 & 72 & 36 & 7 & 1 & 12B3579A864\\
4 & 72 & 36 & 7 & 1 & 123B579A864\\
5 & 72 & 36 & 7 & 4 & 1235B79A846\\
6 & 84 & 36 & 12 & 2 & 12349B78A56\\
7 & 96 & 48 & 15 & 1 & 12349AB6785\\
8 & 114 & 58 & 23 & 1 & 123479AB685\\
9 & 126 & 60 & 17 & 3 & 123489A6B75\\
10 & 102 & 37 & 12 & 4 & 123489A57B6\\
11 & 72 & 36 & 7 & 1 & 123579A864B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 8. The loss from requiring the least favorable position is 16. To see the role of the target maximum, note that its position in $12453$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 120 & 60 & 18 & 1 & 123489AB567\\
2 & 126 & 60 & 23 & 1 & 123479AB685\\
3 & 114 & 58 & 18 & 4 & 123469AB875\\
4 & 98 & 48 & 14 & 1 & 123487AB965\\
5 & 83 & 40 & 12 & 2 & 214368AB975\\
6 & 68 & 32 & 8 & 1 & 21436A8B975\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 2. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 126 & 150 & 44 & 0 & 0 & 0 & 0 & 25440\\
0 & $-$ & 126 & 0 & 0 & 0 & 0 & 0 & 0 & 15120\\
1 & + & 126 & 150 & 44 & 0 & 0 & 0 & 0 & 25440\\
1 & $-$ & 126 & 0 & 0 & 0 & 0 & 0 & 0 & 15120\\
2 & + & 114 & 161 & 55 & 0 & 0 & 0 & 0 & 24990\\
2 & $-$ & 114 & 0 & 0 & 0 & 0 & 0 & 0 & 13680\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 25440, realized by the word $1234689AB75$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 5320 & 2520 & 2576 & 10,10\\
3 & 43956 & 28314 & 28644 & 10,10\\
4 & 192960 & 141120 & 142200 & 10,10\\
5 & 603250 & 473100 & 475760 & 10,10\\
8 & 6555136 & 5666304 & 5683664 & 10,10\\
10 & 20241000 & 18041400 & 18083520 & 10,10\\
20 & 662968000 & 626817600 & 627478040 & 10,10\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $1234689AB75$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 10. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2520,25794,87012,132162,93864,25440).
\]
\end{prop}

There are 15 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
10,10 & 1 & 0 & 0 & 0 & 0 & 0\\
10,11 & 1 & 56 & 274 & 476 & 354 & 96\\
11,11 & 1 & 0 & 198 & 564 & 564 & 192\\
1,10 & 4 & 462 & 1716 & 2646 & 1842 & 480\\
1,11 & 4 & 546 & 2028 & 3138 & 2196 & 576\\
6,10 & 4 & 553 & 2087 & 3283 & 2337 & 624\\
5,10 & 1 & 560 & 2146 & 3428 & 2478 & 672\\
6,11 & 4 & 518 & 2089 & 3464 & 2583 & 720\\
5,11 & 1 & 588 & 2316 & 3780 & 2784 & 768\\
1,1 & 10 & 548 & 2377 & 4186 & 3288 & 960\\
1,6 & 16 & 714 & 2982 & 5082 & 3879 & 1104\\
1,5 & 4 & 686 & 2944 & 5126 & 3984 & 1152\\
6,6 & 10 & 678 & 3003 & 5356 & 4245 & 1248\\
5,6 & 4 & 728 & 3199 & 5654 & 4443 & 1296\\
5,5 & 1 & 672 & 3090 & 5628 & 4524 & 1344\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 12543}\label{t12543}\markright{\normalfont\small\color{ink}Pattern 12543\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $12543$ at length eleven,
\[
       (M_0,M_1,M_2)=(210,105,40).
\]
The unique optimizer of $M_2$ has initial count 200. It is attained by $12345BA9876$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 10 initial occurrences. Even the best ordinary maximizer keeps only 35 against a worst pair, a shortfall of 5.

The symmetry class is
\[
 12543,\quad 32145,\quad 34521,\quad 54123 .
\]

The maximal consecutive monotone runs with consecutive ranks are $12$, $543$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $12$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 1432\\
2 & 2 & 1432\\
3 & 5 & 1243\\
4 & 4 & 1243\\
5 & 3 & 1243\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,6,7,8 of the permutation $12345BA9876$ have values 1,2,B,A,9. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=12345BA9876$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{accent}\circle*{8}}\put(67,52){\color{black!50}\circle*{4}}\put(87,65){\color{black!50}\circle*{4}}\put(107,78){\color{black!50}\circle*{4}}\put(127,156){\color{accent}\circle*{8}}\put(147,143){\color{accent}\circle*{8}}\put(167,130){\color{accent}\circle*{8}}\put(187,117){\color{black!50}\circle*{4}}\put(207,104){\color{black!50}\circle*{4}}\put(227,91){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & 4 & 5 & B & A & 9 & 8 & 7 & 6\\
$a_i$ & 80 & 80 & 80 & 80 & 80 & 100 & 100 & 100 & 100 & 100 & 100\\
Left & 120 & 120 & 120 & 120 & 120 & 100 & 100 & 100 & 100 & 100 & 100\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 1200. The worst single deletion leaves 100 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
2 &  & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
3 &  &  & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
4 &  &  &  & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
5 &  &  &  &  & 60 & 60 & 60 & 60 & 60 & 60\\
6 &  &  &  &  &  & 40 & 40 & 40 & 40 & 40\\
7 &  &  &  &  &  &  & 40 & 40 & 40 & 40\\
8 &  &  &  &  &  &  &  & 40 & 40 & 40\\
9 &  &  &  &  &  &  &  &  & 40 & 40\\
10 &  &  &  &  &  &  &  &  &  & 40\\\bottomrule\end{tabular}\end{center}
The least entry is 40, attained by 15 pairs. For example deleting positions 6 and 7 kills 100 and 100 copies respectively, with 40 counted in both lists. Thus
\[
                200-100-100+40=40 .
\]
The pair array has sum 3000. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 200/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(40,15)$\quad $(60,40)$\end{center}
The variance is $9600/121$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 210/11\rfloor=114$ and $\lfloor15\cdot 210/55\rfloor=57$ once the ordinary maximum has been computed. The respective differences from the true optima are 9 and 17. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 4 & 1 & 0 & 720 & 0 & 720\\
7 & 12 & 1 & 3 & 1 & 0 & 5040\\
8 & 30 & 1 & 10 & 1 & 0 & 40320\\
9 & 60 & 2 & 24 & 1 & 6 & 1\\
10 & 120 & 1 & 60 & 1 & 20 & 1\\
11 & 210 & 1 & 105 & 1 & 40 & 1\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 12543 & 12543 & 12543\\
6 & 126543 & 126543 & 126543\\
7 & 1237654 & 1237654 & 1237654\\
8 & 12387654 & 12387654 & 12387654\\
9 & 123498765 & 123498765 & 123498765\\
10 & 1234A98765 & 1234A98765 & 1234A98765\\
11 & 1234BA98765 & 1234BA98765 & 12345BA9876\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
210 & 35 & 1 & 1234BA98765\\
200 & 40 & 1 & 12345BA9876\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 200 the guarantee is 40. Raising the floor by one reduces the guarantee immediately to 35.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
140 & 32 & 70 & 5 & 20 & 20 & 12436BA9875\\
141 & 1 & 60 & 1 & 0 & 1 & 12543BA9876\\
142 & 7 & 70 & 7 & 28 & 3 & 12347BA9865\\
144 & 20 & 63 & 20 & 18 & 20 & 12354AB9876\\
145 & 2 & 55 & 2 & 0 & 2 & 124B3A98765\\
150 & 40 & 72 & 12 & 27 & 2 & 1235B4A9876\\
156 & 10 & 78 & 10 & 26 & 10 & 12349BA8765\\
160 & 16 & 80 & 9 & 32 & 3 & 13254BA9876\\
165 & 2 & 75 & 2 & 20 & 2 & 1235BA98764\\
168 & 1 & 56 & 1 & 0 & 1 & 123BA987654\\
175 & 3 & 70 & 3 & 0 & 3 & 1243BA98765\\
180 & 10 & 90 & 10 & 36 & 4 & 12354BA9876\\
200 & 1 & 100 & 1 & 40 & 1 & 12345BA9876\\
210 & 1 & 105 & 1 & 35 & 1 & 1234BA98765\\\bottomrule\end{tabular}\end{center}
There are 148 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 120 & 60 & 20 & 1 & B1234A98765\\
2 & 120 & 60 & 20 & 1 & 1B234A98765\\
3 & 135 & 60 & 20 & 1 & 12B34A98765\\
4 & 168 & 75 & 20 & 2 & 123B4A98765\\
5 & 210 & 105 & 35 & 1 & 1234BA98765\\
6 & 200 & 100 & 40 & 1 & 12345BA9876\\
7 & 160 & 78 & 26 & 1 & 1234A9B8765\\
8 & 138 & 66 & 23 & 1 & 1234A98B765\\
9 & 126 & 60 & 21 & 1 & 1234A987B65\\
10 & 120 & 60 & 20 & 1 & 1234A9876B5\\
11 & 120 & 60 & 20 & 1 & 1234A98765B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 6. The loss from requiring the least favorable position is 20. To see the role of the target maximum, note that its position in $12543$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 80 & 40 & 1 & 1 & 1258B47A369\\
3 & 120 & 48 & 20 & 4 & 1234AB89675\\
4 & 160 & 72 & 24 & 10 & 1234AB89765\\
5 & 200 & 100 & 40 & 1 & 12345BA9876\\
6 & 210 & 105 & 36 & 4 & 12354BA9876\\
7 & 175 & 80 & 32 & 3 & 13254BA9876\\
8 & 140 & 70 & 9 & 1 & 321654BA987\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 5. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 210 & 140 & 0 & 0 & 0 & 0 & 0 & 33600\\
0 & $-$ & 210 & 252 & 0 & 46 & 0 & 0 & 0 & 41240\\
1 & + & 210 & 140 & 0 & 0 & 0 & 0 & 0 & 33600\\
1 & $-$ & 210 & 252 & 0 & 46 & 0 & 0 & 0 & 41240\\
2 & + & 200 & 100 & 0 & 0 & 0 & 0 & 0 & 30000\\
2 & $-$ & 200 & 300 & 0 & 70 & 0 & 0 & 0 & 43400\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 43400, realized by the word $12345BA9876$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 8800 & 4800 & 4800 & 6,6\\
3 & 73530 & 50490 & 50490 & 6,6\\
4 & 324480 & 247040 & 247040 & 6,6\\
5 & 1017500 & 821500 & 821500 & 6,6\\
8 & 11105280 & 9751040 & 9751040 & 6,6\\
10 & 34340000 & 30976000 & 30976000 & 6,6\\
20 & 1127920000 & 1072224000 & 1072224000 & 6,6\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12345BA9876$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 6. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (4800,45690,150860,227050,160520,43400).
\]
\end{prop}

There are 16 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
6,6 & 21 & 0 & 0 & 0 & 0 & 0\\
5,6 & 6 & 480 & 2106 & 3644 & 2790 & 792\\
4,6 & 6 & 480 & 2124 & 3704 & 2856 & 816\\
3,6 & 6 & 480 & 2136 & 3744 & 2900 & 832\\
1,6 & 12 & 480 & 2142 & 3764 & 2922 & 840\\
5,5 & 1 & 480 & 2922 & 5964 & 5112 & 1584\\
4,5 & 1 & 700 & 3491 & 6570 & 5367 & 1608\\
3,5 & 1 & 700 & 3503 & 6610 & 5411 & 1624\\
4,4 & 1 & 480 & 2931 & 6042 & 5226 & 1632\\
1,5 & 2 & 700 & 3509 & 6630 & 5433 & 1632\\
3,4 & 1 & 700 & 3519 & 6666 & 5475 & 1648\\
1,4 & 2 & 700 & 3525 & 6686 & 5497 & 1656\\
3,3 & 1 & 480 & 2937 & 6094 & 5302 & 1664\\
1,3 & 2 & 700 & 3535 & 6722 & 5539 & 1672\\
1,1 & 2 & 480 & 2940 & 6120 & 5340 & 1680\\
1,2 & 1 & 700 & 3539 & 6738 & 5559 & 1680\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 13254}\label{t13254}\markright{\normalfont\small\color{ink}Pattern 13254\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $13254$ at length eleven,
\[
       (M_0,M_1,M_2)=(120,63,25).
\]
The unique optimizer of $M_2$ has initial count 120. It is attained by $1327654BA98$.
\end{prop}

The initial maximum and the two-deletion maximum are compatible here. Of the 5 initial maximizers, 1 also attain the best guarantee against two deletions. The distinction between choosing a favorable maximizer and choosing arbitrarily can be read from these multiplicities.

The symmetry class is
\[
 13254,\quad 21435,\quad 45231,\quad 53412 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $32$, $54$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $32$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 2143\\
2 & 3 & 1243\\
3 & 2 & 1243\\
4 & 5 & 1324\\
5 & 4 & 1324\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,3,4,5 of the permutation $1327654BA98$ have values 1,3,2,7,6. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=1327654BA98$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,52){\color{accent}\circle*{8}}\put(67,39){\color{accent}\circle*{8}}\put(87,104){\color{accent}\circle*{8}}\put(107,91){\color{accent}\circle*{8}}\put(127,78){\color{black!50}\circle*{4}}\put(147,65){\color{black!50}\circle*{4}}\put(167,156){\color{black!50}\circle*{4}}\put(187,143){\color{black!50}\circle*{4}}\put(207,130){\color{black!50}\circle*{4}}\put(227,117){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 3 & 2 & 7 & 6 & 5 & 4 & B & A & 9 & 8\\
$a_i$ & 48 & 48 & 48 & 57 & 57 & 57 & 57 & 57 & 57 & 57 & 57\\
Left & 72 & 72 & 72 & 63 & 63 & 63 & 63 & 63 & 63 & 63 & 63\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 720. The worst single deletion leaves 63 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
2 &  & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
3 &  &  & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
4 &  &  &  & 25 & 25 & 25 & 33 & 33 & 33 & 33\\
5 &  &  &  &  & 25 & 25 & 33 & 33 & 33 & 33\\
6 &  &  &  &  &  & 25 & 33 & 33 & 33 & 33\\
7 &  &  &  &  &  &  & 33 & 33 & 33 & 33\\
8 &  &  &  &  &  &  &  & 25 & 25 & 25\\
9 &  &  &  &  &  &  &  &  & 25 & 25\\
10 &  &  &  &  &  &  &  &  &  & 25\\\bottomrule\end{tabular}\end{center}
The least entry is 25, attained by 12 pairs. For example deleting positions 4 and 5 kills 57 and 57 copies respectively, with 19 counted in both lists. Thus
\[
                120-57-57+19=25 .
\]
The pair array has sum 1800. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 120/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(25,12)$\quad $(33,16)$\quad $(36,27)$\end{center}
The variance is $11076/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 120/11\rfloor=65$ and $\lfloor15\cdot 120/55\rfloor=32$ once the ordinary maximum has been computed. The respective differences from the true optima are 2 and 7. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 2 & 0 & 720 & 0 & 720\\
7 & 9 & 1 & 1 & 1 & 0 & 5040\\
8 & 18 & 4 & 6 & 2 & 0 & 40320\\
9 & 36 & 5 & 13 & 1 & 3 & 1\\
10 & 72 & 2 & 36 & 2 & 9 & 1\\
11 & 120 & 5 & 63 & 1 & 25 & 1\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 13254 & 13254 & 13254\\
6 & 132654 & 132654 & 132654\\
7 & 1432765 & 1325476 & 1432765\\
8 & 12543876 & 12543876 & 12543876\\
9 & 125439876 & 132654987 & 132654987\\
10 & 126543A987 & 126543A987 & 1432765A98\\
11 & 1327654BA98 & 1327654BA98 & 1327654BA98\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
120 & 25 & 1 & 1327654BA98\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 120 the guarantee is 25. A higher floor is infeasible.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
90 & 172 & 45 & 4 & 12 & 16 & 1243765BA98\\
91 & 3 & 40 & 2 & 12 & 1 & 1472653BA98\\
93 & 12 & 43 & 2 & 12 & 4 & 1362754BA98\\
94 & 2 & 46 & 2 & 17 & 2 & 132765B4A98\\
96 & 44 & 48 & 32 & 16 & 2 & 2417653BA98\\
97 & 2 & 42 & 2 & 6 & 2 & 1376254BA98\\
99 & 2 & 45 & 2 & 18 & 2 & 1432765BA98\\
100 & 15 & 40 & 12 & 0 & 15 & 125643BA987\\
101 & 6 & 44 & 6 & 6 & 6 & 1326754BA98\\
102 & 12 & 51 & 10 & 17 & 4 & 1247653BA98\\
103 & 2 & 41 & 2 & 10 & 2 & 132654BA987\\
105 & 2 & 54 & 2 & 18 & 2 & 1372654BA98\\
108 & 21 & 54 & 21 & 18 & 5 & 1237654BA98\\
120 & 5 & 63 & 1 & 25 & 1 & 1327654BA98\\\bottomrule\end{tabular}\end{center}
There are 104 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 72 & 36 & 9 & 1 & B1432765A98\\
2 & 72 & 36 & 9 & 1 & 1B432765A98\\
3 & 72 & 36 & 9 & 1 & 14B32765A98\\
4 & 72 & 36 & 11 & 2 & 132B654A987\\
5 & 80 & 36 & 10 & 2 & 1326B54A987\\
6 & 96 & 44 & 12 & 1 & 13276B54A98\\
7 & 120 & 60 & 17 & 1 & 132765B4A98\\
8 & 120 & 63 & 25 & 1 & 1327654BA98\\
9 & 103 & 48 & 18 & 1 & 14328765BA9\\
10 & 84 & 36 & 13 & 1 & 132654987BA\\
11 & 72 & 36 & 9 & 1 & 1432765A98B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 8. The loss from requiring the least favorable position is 16. To see the role of the target maximum, note that its position in $13254$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 1 & 1369258B47A\\
3 & 64 & 32 & 6 & 1 & 13625948B7A\\
4 & 80 & 36 & 10 & 1 & 1254837B6A9\\
5 & 96 & 48 & 14 & 1 & 1254387B6A9\\
6 & 108 & 54 & 18 & 2 & 1237654BA98\\
7 & 120 & 63 & 25 & 1 & 1327654BA98\\
8 & 120 & 60 & 18 & 1 & 3217654BA98\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 7. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
0 & $-$ & 120 & 176 & 64 & 0 & 0 & 0 & 0 & 26880\\
1 & + & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
1 & $-$ & 120 & 176 & 64 & 0 & 0 & 0 & 0 & 26880\\
2 & + & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
2 & $-$ & 120 & 176 & 64 & 0 & 0 & 0 & 0 & 26880\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 26880, realized by the word $1327654BA98$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 5376 & 3036 & 3036 & 4,4\\
3 & 45144 & 31725 & 31725 & 4,4\\
4 & 199680 & 154672 & 154672 & 4,4\\
5 & 627000 & 513225 & 513225 & 4,4\\
8 & 6856704 & 6072000 & 6072000 & 4,4\\
10 & 21216000 & 19267900 & 19267900 & 4,4\\
20 & 697728000 & 665511600 & 665511600 & 4,4\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $1327654BA98$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 4. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (3036,28689,94258,141348,99648,26880).
\]
\end{prop}

There are 6 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
4,4 & 20 & 0 & 0 & 0 & 0 & 0\\
4,8 & 16 & 114 & 336 & 362 & 132 & 0\\
1,4 & 24 & 198 & 747 & 1136 & 768 & 192\\
1,1 & 1 & 100 & 647 & 1374 & 1212 & 384\\
2,2 & 3 & 212 & 931 & 1654 & 1308 & 384\\
1,2 & 2 & 268 & 1139 & 1902 & 1404 & 384\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 13425}\label{t13425}\markright{\normalfont\small\color{ink}Pattern 13425\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $13425$ at length eleven,
\[
       (M_0,M_1,M_2)=(80,40,8).
\]
Exactly 9 permutations attain $M_2$. Among these the greatest initial count is 59. It is attained by $12564893A7B$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 21 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 8.

The symmetry class is
\[
 13425,\quad 14235,\quad 52431,\quad 53241 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $34$, $2$, $5$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $34$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 2314\\
2 & 3 & 1324\\
3 & 4 & 1324\\
4 & 2 & 1234\\
5 & 5 & 1342\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,3,4,5,6 of the permutation $12564893A7B$ have values 1,5,6,4,8. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=12564893A7B$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,78){\color{accent}\circle*{8}}\put(87,91){\color{accent}\circle*{8}}\put(107,65){\color{accent}\circle*{8}}\put(127,117){\color{accent}\circle*{8}}\put(147,130){\color{black!50}\circle*{4}}\put(167,52){\color{black!50}\circle*{4}}\put(187,143){\color{black!50}\circle*{4}}\put(207,104){\color{black!50}\circle*{4}}\put(227,156){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 5 & 6 & 4 & 8 & 9 & 3 & A & 7 & B\\
$a_i$ & 25 & 25 & 27 & 27 & 21 & 28 & 28 & 34 & 28 & 19 & 33\\
Left & 34 & 34 & 32 & 32 & 38 & 31 & 31 & 25 & 31 & 40 & 26\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 354. The worst single deletion leaves 25 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 9 & 19 & 19 & 22 & 17 & 17 & 17 & 17 & 20 & 13\\
2 &  & 19 & 19 & 22 & 17 & 17 & 17 & 17 & 20 & 13\\
3 &  &  & 21 & 21 & 12 & 12 & 12 & 14 & 20 & 10\\
4 &  &  &  & 21 & 12 & 12 & 12 & 14 & 20 & 10\\
5 &  &  &  &  & 18 & 18 & 12 & 18 & 24 & 14\\
6 &  &  &  &  &  & 12 & 13 & 16 & 22 & 16\\
7 &  &  &  &  &  &  & 13 & 16 & 22 & 16\\
8 &  &  &  &  &  &  &  & 13 & 8 & 8\\
9 &  &  &  &  &  &  &  &  & 22 & 8\\
10 &  &  &  &  &  &  &  &  &  & 22\\\bottomrule\end{tabular}\end{center}
The least entry is 8, attained by 3 pairs. For example deleting positions 8 and 10 kills 34 and 19 copies respectively, with 2 counted in both lists. Thus
\[
                59-34-19+2=8 .
\]
The pair array has sum 885. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 59/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(8,3)$\quad $(9,1)$\quad $(10,2)$\quad $(12,8)$\\$(13,5)$\quad $(14,3)$\quad $(16,4)$\quad $(17,8)$\\$(18,3)$\quad $(19,4)$\quad $(20,4)$\quad $(21,3)$\\$(22,6)$\quad $(24,1)$\end{center}
The variance is $10698/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 80/11\rfloor=43$ and $\lfloor15\cdot 80/55\rfloor=21$ once the ordinary maximum has been computed. The respective differences from the true optima are 3 and 13. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 6 & 9 & 0 & 5040 & 0 & 5040\\
8 & 13 & 2 & 3 & 2 & 0 & 40320\\
9 & 26 & 4 & 8 & 8 & 0 & 362880\\
10 & 48 & 8 & 24 & 8 & 3 & 9\\
11 & 80 & 16 & 40 & 8 & 8 & 9\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 13425 & 13425 & 13425\\
6 & 134526 & 134526 & 134526\\
7 & 1245637 & 1245637 & 1245637\\
8 & 13567428 & 13562748 & 13567428\\
9 & 125674839 & 125673489 & 125674839\\
10 & 125678349A & 125678349A & 135278694A\\
11 & 125678934AB & 125678934AB & 12564893A7B\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
80 & 0 & 16 & 124678953AB\\
73 & 3 & 8 & 125786934AB\\
72 & 6 & 4 & 125784963AB\\
63 & 7 & 4 & 12568493A7B\\
59 & 8 & 4 & 12564893A7B\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 59 the guarantee is 8. Raising the floor by one reduces the guarantee immediately to 7.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
64 & 243 & 32 & 64 & 6 & 14 & 125648973AB\\
65 & 56 & 32 & 8 & 6 & 4 & 12578493A6B\\
66 & 202 & 34 & 8 & 6 & 4 & 12578496A3B\\
67 & 35 & 27 & 8 & 3 & 12 & 124785963AB\\
68 & 78 & 32 & 24 & 4 & 8 & 125684973AB\\
69 & 48 & 32 & 8 & 3 & 12 & 124786953AB\\
70 & 92 & 34 & 16 & 2 & 8 & 125689473AB\\
71 & 4 & 24 & 4 & 0 & 4 & 12678935A4B\\
72 & 156 & 36 & 132 & 6 & 4 & 125784963AB\\
73 & 8 & 38 & 8 & 3 & 8 & 125786934AB\\
74 & 28 & 37 & 8 & 0 & 28 & 125789463AB\\
75 & 4 & 27 & 4 & 0 & 4 & 124678593AB\\
76 & 12 & 38 & 4 & 0 & 12 & 124678935AB\\
80 & 16 & 40 & 8 & 0 & 16 & 124678953AB\\\bottomrule\end{tabular}\end{center}
There are 78 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 48 & 24 & 3 & 9 & B134278596A\\
2 & 48 & 24 & 3 & 9 & 1B34278596A\\
3 & 48 & 24 & 3 & 9 & 13B4278596A\\
4 & 48 & 24 & 3 & 9 & 134B278596A\\
5 & 48 & 24 & 3 & 12 & 1342B78596A\\
6 & 48 & 24 & 4 & 1 & 13564B2897A\\
7 & 52 & 24 & 4 & 3 & 134786B295A\\
8 & 60 & 24 & 5 & 1 & 1342786B95A\\
9 & 72 & 36 & 7 & 1 & 13572896B4A\\
10 & 80 & 40 & 8 & 3 & 124786395BA\\
11 & 80 & 40 & 8 & 6 & 124786395AB\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 10, 11. The loss from requiring the least favorable position is 5. To see the role of the target maximum, note that its position in $13425$ is 5. If an occurrence uses the host maximum, it must therefore use 4 earlier and 0 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{4}\binom{11-i}{0}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 80 & 40 & 4 & 3 & 125689347AB\\
2 & 80 & 40 & 7 & 3 & 135628947AB\\
3 & 80 & 40 & 8 & 4 & 124786395AB\\
4 & 80 & 40 & 8 & 4 & 124786395BA\\
5 & 74 & 38 & 8 & 1 & 214786395BA\\
6 & 64 & 32 & 4 & 3 & 215874963BA\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 3. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 80 & 40 & 0 & 0 & 0 & 0 & 0 & 12000\\
0 & $-$ & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
1 & + & 80 & 40 & 0 & 0 & 0 & 0 & 0 & 12000\\
1 & $-$ & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
2 & + & 59 & 62 & 0 & 0 & 0 & 0 & 0 & 10800\\
2 & $-$ & 59 & 0 & 0 & 0 & 0 & 0 & 0 & 7080\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 12000, realized by the word $125678934AB$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 2880 & 1440 & 1440 & 1,1\\
3 & 22680 & 15120 & 15120 & 1,1\\
4 & 97280 & 72960 & 72960 & 1,1\\
5 & 300000 & 240000 & 240000 & 1,1\\
8 & 3194880 & 2795520 & 2795520 & 1,1\\
10 & 9800000 & 8820000 & 8820000 & 1,1\\
20 & 316800000 & 300960000 & 300960000 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $125678934AB$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1440,13680,44160,65040,45120,12000).
\]
\end{prop}

There are 4 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 9 & 0 & 0 & 0 & 0 & 0\\
1,8 & 12 & 180 & 450 & 440 & 150 & 0\\
1,3 & 30 & 288 & 972 & 1416 & 948 & 240\\
3,3 & 15 & 352 & 1376 & 2272 & 1704 & 480\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 13452}\label{t13452}\markright{\normalfont\small\color{ink}Pattern 13452\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $13452$ at length eleven,
\[
       (M_0,M_1,M_2)=(140,70,16).
\]
Exactly 8 permutations attain $M_2$. Among these the greatest initial count is 102. It is attained by $124789AB563$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 38 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 16.

The symmetry class is
\[
 13452,\quad 15234,\quad 23415,\quad 25431,\quad 41235,\quad 43251,\quad 51432,\quad 53214 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $345$, $2$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $345$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 2341\\
2 & 3 & 1342\\
3 & 4 & 1342\\
4 & 5 & 1342\\
5 & 2 & 1234\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,3,4,5,11 of the permutation $124789AB563$ have values 1,4,7,8,3. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=124789AB563$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,65){\color{accent}\circle*{8}}\put(87,104){\color{accent}\circle*{8}}\put(107,117){\color{accent}\circle*{8}}\put(127,130){\color{black!50}\circle*{4}}\put(147,143){\color{black!50}\circle*{4}}\put(167,156){\color{black!50}\circle*{4}}\put(187,78){\color{black!50}\circle*{4}}\put(207,91){\color{black!50}\circle*{4}}\put(227,52){\color{accent}\circle*{8}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 4 & 7 & 8 & 9 & A & B & 5 & 6 & 3\\
$a_i$ & 41 & 41 & 42 & 56 & 56 & 56 & 56 & 56 & 32 & 32 & 42\\
Left & 61 & 61 & 60 & 46 & 46 & 46 & 46 & 46 & 70 & 70 & 60\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 612. The worst single deletion leaves 46 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 20 & 30 & 27 & 27 & 27 & 27 & 27 & 40 & 40 & 40\\
2 &  & 30 & 27 & 27 & 27 & 27 & 27 & 40 & 40 & 40\\
3 &  &  & 24 & 24 & 24 & 24 & 24 & 40 & 40 & 40\\
4 &  &  &  & 16 & 16 & 16 & 16 & 32 & 32 & 24\\
5 &  &  &  &  & 16 & 16 & 16 & 32 & 32 & 24\\
6 &  &  &  &  &  & 16 & 16 & 32 & 32 & 24\\
7 &  &  &  &  &  &  & 16 & 32 & 32 & 24\\
8 &  &  &  &  &  &  &  & 32 & 32 & 24\\
9 &  &  &  &  &  &  &  &  & 40 & 30\\
10 &  &  &  &  &  &  &  &  &  & 30\\\bottomrule\end{tabular}\end{center}
The least entry is 16, attained by 10 pairs. For example deleting positions 4 and 5 kills 56 and 56 copies respectively, with 26 counted in both lists. Thus
\[
                102-56-56+26=16 .
\]
The pair array has sum 1530. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 102/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(16,10)$\quad $(20,1)$\quad $(24,10)$\quad $(27,10)$\\$(30,4)$\quad $(32,10)$\quad $(40,10)$\end{center}
The variance is $7234/121$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 140/11\rfloor=76$ and $\lfloor15\cdot 140/55\rfloor=38$ once the ordinary maximum has been computed. The respective differences from the true optima are 6 and 22. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 4 & 1 & 0 & 720 & 0 & 720\\
7 & 10 & 1 & 1 & 2 & 0 & 5040\\
8 & 20 & 5 & 4 & 6 & 0 & 40320\\
9 & 40 & 10 & 16 & 4 & 1 & 6\\
10 & 80 & 4 & 40 & 4 & 4 & 27\\
11 & 140 & 4 & 70 & 4 & 16 & 8\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 13452 & 13452 & 13452\\
6 & 134562 & 134562 & 134562\\
7 & 1345672 & 1356724 & 1345672\\
8 & 12456783 & 13567824 & 12456783\\
9 & 125678934 & 125678934 & 135789462\\
10 & 1256789A34 & 1256789A34 & 135789A462\\
11 & 1256789AB34 & 1256789AB34 & 124789AB563\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
140 & 0 & 4 & 1256789AB34\\
110 & 10 & 12 & 125789AB346\\
102 & 16 & 2 & 124789AB563\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 102 the guarantee is 16. Raising the floor by one reduces the guarantee immediately to 10.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
104 & 40 & 52 & 40 & 0 & 40 & 125678AB934\\
105 & 20 & 40 & 3 & 10 & 3 & 135789AB246\\
106 & 2 & 40 & 2 & 10 & 2 & 135789AB624\\
107 & 1 & 40 & 1 & 10 & 1 & 135789AB462\\
108 & 20 & 48 & 20 & 0 & 20 & 1246789BA35\\
110 & 46 & 52 & 12 & 10 & 12 & 125789AB346\\
112 & 6 & 40 & 2 & 0 & 6 & 12456789AB3\\
115 & 9 & 55 & 4 & 0 & 9 & 136789AB245\\
116 & 2 & 40 & 2 & 0 & 2 & 1346789AB25\\
117 & 1 & 40 & 1 & 0 & 1 & 1346789AB52\\
120 & 48 & 60 & 48 & 0 & 48 & 1236789AB45\\
126 & 2 & 35 & 2 & 0 & 2 & 1356789AB24\\
130 & 4 & 60 & 4 & 0 & 4 & 1246789AB35\\
140 & 4 & 70 & 4 & 0 & 4 & 1256789AB34\\\bottomrule\end{tabular}\end{center}
There are 117 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 80 & 40 & 4 & 27 & B124789A563\\
2 & 80 & 40 & 4 & 27 & 1B24789A563\\
3 & 80 & 40 & 4 & 27 & 12B4789A563\\
4 & 80 & 40 & 4 & 29 & 124B789A563\\
5 & 84 & 40 & 4 & 29 & 1247B89A563\\
6 & 92 & 44 & 5 & 6 & 13578B9A246\\
7 & 104 & 52 & 9 & 2 & 12489AB5673\\
8 & 120 & 60 & 16 & 8 & 124789AB563\\
9 & 140 & 70 & 12 & 8 & 124789A5B36\\
10 & 112 & 40 & 9 & 2 & 135789A24B6\\
11 & 80 & 40 & 4 & 27 & 124789A563B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 8. The loss from requiring the least favorable position is 12. To see the role of the target maximum, note that its position in $13452$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 140 & 70 & 16 & 1 & 134789AB256\\
2 & 140 & 70 & 16 & 5 & 124789AB563\\
3 & 140 & 70 & 16 & 2 & 134789AB652\\
4 & 120 & 60 & 14 & 1 & 214789AB653\\
5 & 100 & 48 & 9 & 1 & 321789AB654\\
6 & 80 & 32 & 4 & 1 & 216497AB853\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 1. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 140 & 168 & 0 & 28 & 0 & 0 & 0 & 27440\\
0 & $-$ & 140 & 0 & 0 & 0 & 0 & 0 & 0 & 16800\\
1 & + & 140 & 168 & 0 & 28 & 0 & 0 & 0 & 27440\\
1 & $-$ & 140 & 0 & 0 & 0 & 0 & 0 & 0 & 16800\\
2 & + & 102 & 192 & 0 & 46 & 0 & 0 & 0 & 24680\\
2 & $-$ & 102 & 0 & 0 & 0 & 0 & 0 & 0 & 12240\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 27440, realized by the word $1256789AB34$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 5824 & 2912 & 2912 & 1,1\\
3 & 47880 & 31920 & 31920 & 1,1\\
4 & 209664 & 157248 & 157248 & 1,1\\
5 & 654500 & 523600 & 523600 & 1,1\\
8 & 7096320 & 6209280 & 6209280 & 1,1\\
10 & 21896000 & 19706400 & 19706400 & 1,1\\
20 & 716128000 & 680321600 & 680321600 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $1256789AB34$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2912,29008,96320,144704,101920,27440).
\]
\end{prop}

There are 4 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 6 & 0 & 0 & 0 & 0 & 0\\
1,10 & 4 & 364 & 966 & 980 & 343 & 0\\
1,3 & 28 & 520 & 1760 & 2512 & 1624 & 392\\
3,3 & 28 & 608 & 2356 & 3832 & 2828 & 784\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 13524}\label{t13524}\markright{\normalfont\small\color{ink}Pattern 13524\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $13524$ at length eleven,
\[
       (M_0,M_1,M_2)=(61,29,8).
\]
Exactly 6 permutations attain $M_2$. Among these the greatest initial count is 61. It is attained by $12468AB3579$.
\end{prop}

The initial maximum and the two-deletion maximum are compatible here. Of the 4 initial maximizers, 4 also attain the best guarantee against two deletions. The distinction between choosing a favorable maximizer and choosing arbitrarily can be read from these multiplicities.

The symmetry class is
\[
 13524,\quad 14253,\quad 24135,\quad 31425,\quad 35241,\quad 42531,\quad 52413,\quad 53142 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $3$, $5$, $2$, $4$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

No two consecutive positions have consecutive ranks. In every monotone inflation each occurrence therefore chooses five different blocks. Both orientations of the blocks give identical counts.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 2413\\
2 & 3 & 1423\\
3 & 5 & 1324\\
4 & 2 & 1243\\
5 & 4 & 1342\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,3,4,8,9 of the permutation $12468AB3579$ have values 1,4,6,3,5. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=12468AB3579$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,65){\color{accent}\circle*{8}}\put(87,91){\color{accent}\circle*{8}}\put(107,117){\color{black!50}\circle*{4}}\put(127,143){\color{black!50}\circle*{4}}\put(147,156){\color{black!50}\circle*{4}}\put(167,52){\color{accent}\circle*{8}}\put(187,78){\color{accent}\circle*{8}}\put(207,104){\color{black!50}\circle*{4}}\put(227,130){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 4 & 6 & 8 & A & B & 3 & 5 & 7 & 9\\
$a_i$ & 25 & 25 & 27 & 29 & 27 & 25 & 25 & 32 & 29 & 29 & 32\\
Left & 36 & 36 & 34 & 32 & 34 & 36 & 36 & 29 & 32 & 32 & 29\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 366. The worst single deletion leaves 29 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 11 & 18 & 18 & 19 & 21 & 21 & 20 & 18 & 18 & 16\\
2 &  & 18 & 18 & 19 & 21 & 21 & 20 & 18 & 18 & 16\\
3 &  &  & 12 & 16 & 19 & 19 & 20 & 20 & 16 & 12\\
4 &  &  &  & 12 & 18 & 18 & 12 & 20 & 20 & 12\\
5 &  &  &  &  & 18 & 18 & 12 & 16 & 20 & 20\\
6 &  &  &  &  &  & 11 & 16 & 18 & 18 & 20\\
7 &  &  &  &  &  &  & 16 & 18 & 18 & 20\\
8 &  &  &  &  &  &  &  & 8 & 12 & 9\\
9 &  &  &  &  &  &  &  &  & 12 & 12\\
10 &  &  &  &  &  &  &  &  &  & 8\\\bottomrule\end{tabular}\end{center}
The least entry is 8, attained by 2 pairs. For example deleting positions 8 and 9 kills 32 and 29 copies respectively, with 8 counted in both lists. Thus
\[
                61-32-29+8=8 .
\]
The pair array has sum 915. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 61/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(8,2)$\quad $(9,1)$\quad $(11,2)$\quad $(12,9)$\\$(16,7)$\quad $(18,16)$\quad $(19,4)$\quad $(20,10)$\\$(21,4)$\end{center}
The variance is $7796/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 61/11\rfloor=33$ and $\lfloor15\cdot 61/55\rfloor=16$ once the ordinary maximum has been computed. The respective differences from the true optima are 4 and 8. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 2 & 10 & 0 & 720 & 0 & 720\\
7 & 6 & 1 & 1 & 1 & 0 & 5040\\
8 & 11 & 4 & 2 & 18 & 0 & 40320\\
9 & 21 & 1 & 6 & 6 & 1 & 2\\
10 & 36 & 6 & 16 & 34 & 3 & 2\\
11 & 61 & 4 & 29 & 4 & 8 & 6\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 13524 & 13524 & 13524\\
6 & 124635 & 124635 & 124635\\
7 & 1357246 & 1357246 & 1357246\\
8 & 12468357 & 12468357 & 12468357\\
9 & 135792468 & 135792468 & 135792468\\
10 & 1257A49368 & 1257A49368 & 135A279468\\
11 & 12468AB3579 & 12468AB3579 & 12468AB3579\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
61 & 8 & 4 & 12468AB3579\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 61 the guarantee is 8. A higher floor is infeasible.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
44 & 2079 & 21 & 1 & 6 & 6 & 1248B6A3597\\
45 & 634 & 20 & 8 & 5 & 2 & 13468B5A279\\
46 & 1001 & 22 & 40 & 6 & 8 & 12479B63A58\\
47 & 264 & 21 & 5 & 6 & 1 & 136B258A479\\
48 & 1317 & 24 & 560 & 6 & 2 & 1258B36A479\\
49 & 182 & 22 & 16 & 6 & 9 & 12468A3B579\\
50 & 262 & 24 & 2 & 6 & 4 & 1248B6A3579\\
51 & 52 & 23 & 4 & 6 & 2 & 12479B36A58\\
52 & 228 & 24 & 42 & 6 & 3 & 1247B6A3958\\
53 & 45 & 25 & 2 & 6 & 6 & 12368B5A479\\
54 & 55 & 25 & 2 & 6 & 18 & 124689B357A\\
55 & 11 & 24 & 10 & 8 & 2 & 12468B3A579\\
56 & 67 & 27 & 2 & 6 & 3 & 1258B47A369\\
61 & 4 & 29 & 4 & 8 & 4 & 12468AB3579\\\bottomrule\end{tabular}\end{center}
There are 58 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 36 & 16 & 3 & 2 & B135927A468\\
2 & 36 & 16 & 3 & 2 & 1B35927A468\\
3 & 41 & 16 & 5 & 3 & 13B2579A468\\
4 & 50 & 21 & 6 & 3 & 136B258A479\\
5 & 56 & 27 & 6 & 21 & 1247B693A58\\
6 & 61 & 29 & 8 & 4 & 12468B3A579\\
7 & 61 & 29 & 8 & 2 & 12468AB3579\\
8 & 50 & 22 & 6 & 4 & 12468A3B579\\
9 & 40 & 16 & 4 & 7 & 12584A37B69\\
10 & 36 & 16 & 3 & 2 & 135927A46B8\\
11 & 36 & 16 & 3 & 2 & 135927A468B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 6, 7. The loss from requiring the least favorable position is 5. To see the role of the target maximum, note that its position in $13524$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 61 & 29 & 8 & 1 & 12468AB3579\\
2 & 61 & 29 & 8 & 3 & 12468B3A579\\
3 & 61 & 29 & 8 & 2 & 21468B3A579\\
4 & 56 & 26 & 6 & 9 & 1427B6A3958\\
5 & 56 & 24 & 3 & 23 & 1428B73A659\\
6 & 52 & 24 & 2 & 2 & 215984B73A6\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 1. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\
0 & $-$ & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\
1 & + & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\
1 & $-$ & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\
2 & + & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\
2 & $-$ & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 7320, realized by the word $12468AB3579$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 1952 & 928 & 1024 & 8,8\\
3 & 14823 & 9639 & 9963 & 8,8\\
4 & 62464 & 46080 & 46848 & 8,8\\
5 & 190625 & 150625 & 152125 & 8,8\\
8 & 1998848 & 1736704 & 1742848 & 8,8\\
10 & 6100000 & 5460000 & 5472000 & 8,8\\
20 & 195200000 & 184960000 & 185056000 & 8,8\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12468AB3579$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 8. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (928,8711,27730,40374,27744,7320).
\]
\end{prop}

There are 21 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
8,8 & 2 & 0 & 0 & 0 & 0 & 0\\
8,11 & 1 & 96 & 228 & 216 & 72 & 0\\
8,9 & 2 & 112 & 347 & 474 & 300 & 72\\
4,8 & 4 & 144 & 423 & 546 & 324 & 72\\
3,11 & 2 & 160 & 515 & 730 & 480 & 120\\
3,8 & 2 & 224 & 667 & 874 & 528 & 120\\
4,4 & 3 & 96 & 390 & 660 & 504 & 144\\
9,10 & 1 & 168 & 561 & 822 & 558 & 144\\
4,9 & 2 & 232 & 713 & 966 & 606 & 144\\
1,11 & 4 & 208 & 683 & 986 & 660 & 168\\
1,8 & 4 & 240 & 759 & 1058 & 684 & 168\\
3,4 & 2 & 184 & 653 & 1006 & 714 & 192\\
3,10 & 2 & 216 & 729 & 1078 & 738 & 192\\
3,9 & 2 & 248 & 805 & 1150 & 762 & 192\\
3,3 & 2 & 160 & 650 & 1100 & 840 & 240\\
3,5 & 1 & 232 & 821 & 1262 & 894 & 240\\
1,4 & 12 & 248 & 859 & 1298 & 906 & 240\\
1,3 & 4 & 264 & 951 & 1482 & 1062 & 288\\\bottomrule\end{tabular}\end{center}\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,5 & 4 & 272 & 970 & 1500 & 1068 & 288\\
1,1 & 6 & 224 & 910 & 1540 & 1176 & 336\\
1,6 & 4 & 304 & 1100 & 1720 & 1236 & 336\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 13542}\label{t13542}\markright{\normalfont\small\color{ink}Pattern 13542\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $13542$ at length eleven,
\[
       (M_0,M_1,M_2)=(88,42,12).
\]
Exactly 12 permutations attain $M_2$. Among these the greatest initial count is 88. It is attained by $12468BA9753$.
\end{prop}

The initial maximum and the two-deletion maximum are compatible here. Of the 2 initial maximizers, 2 also attain the best guarantee against two deletions. The distinction between choosing a favorable maximizer and choosing arbitrarily can be read from these multiplicities.

The symmetry class is
\[
 13542,\quad 15243,\quad 24531,\quad 32415,\quad 34251,\quad 42135,\quad 51423,\quad 53124 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $3$, $54$, $2$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $54$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 2431\\
2 & 3 & 1432\\
3 & 5 & 1342\\
4 & 4 & 1342\\
5 & 2 & 1243\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,3,4,10,11 of the permutation $12468BA9753$ have values 1,4,6,5,3. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=12468BA9753$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,65){\color{accent}\circle*{8}}\put(87,91){\color{accent}\circle*{8}}\put(107,117){\color{black!50}\circle*{4}}\put(127,156){\color{black!50}\circle*{4}}\put(147,143){\color{black!50}\circle*{4}}\put(167,130){\color{black!50}\circle*{4}}\put(187,104){\color{black!50}\circle*{4}}\put(207,78){\color{accent}\circle*{8}}\put(227,52){\color{accent}\circle*{8}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 4 & 6 & 8 & B & A & 9 & 7 & 5 & 3\\
$a_i$ & 36 & 36 & 39 & 40 & 36 & 41 & 41 & 41 & 42 & 42 & 46\\
Left & 52 & 52 & 49 & 48 & 52 & 47 & 47 & 47 & 46 & 46 & 42\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 528. The worst single deletion leaves 42 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 16 & 26 & 27 & 29 & 27 & 27 & 27 & 26 & 26 & 29\\
2 &  & 26 & 27 & 29 & 27 & 27 & 27 & 26 & 26 & 29\\
3 &  &  & 18 & 24 & 23 & 23 & 23 & 24 & 29 & 29\\
4 &  &  &  & 20 & 24 & 24 & 24 & 29 & 29 & 18\\
5 &  &  &  &  & 29 & 29 & 29 & 29 & 24 & 18\\
6 &  &  &  &  &  & 22 & 22 & 20 & 22 & 19\\
7 &  &  &  &  &  &  & 22 & 20 & 22 & 19\\
8 &  &  &  &  &  &  &  & 20 & 22 & 19\\
9 &  &  &  &  &  &  &  &  & 18 & 18\\
10 &  &  &  &  &  &  &  &  &  & 12\\\bottomrule\end{tabular}\end{center}
The least entry is 12, attained by one pair. For example deleting positions 10 and 11 kills 42 and 46 copies respectively, with 12 counted in both lists. Thus
\[
                88-42-46+12=12 .
\]
The pair array has sum 1320. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 88/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(12,1)$\quad $(16,1)$\quad $(18,5)$\quad $(19,3)$\\$(20,4)$\quad $(22,6)$\quad $(23,3)$\quad $(24,6)$\\$(26,6)$\quad $(27,8)$\quad $(29,12)$\end{center}
The variance is $190/11$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 88/11\rfloor=48$ and $\lfloor15\cdot 88/55\rfloor=24$ once the ordinary maximum has been computed. The respective differences from the true optima are 6 and 12. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 7 & 1 & 1 & 1 & 0 & 5040\\
8 & 16 & 1 & 3 & 4 & 0 & 40320\\
9 & 29 & 3 & 9 & 2 & 1 & 1\\
10 & 52 & 3 & 24 & 8 & 4 & 2\\
11 & 88 & 2 & 42 & 2 & 12 & 12\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 13542 & 13542 & 13542\\
6 & 136542 & 136542 & 136542\\
7 & 1357642 & 1357642 & 1357642\\
8 & 13587642 & 13587642 & 13587642\\
9 & 124698753 & 124698753 & 135798642\\
10 & 1246A98753 & 1256A98734 & 12468A9753\\
11 & 12468BA9753 & 12468BA9753 & 12468BA9753\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
88 & 12 & 2 & 12468BA9753\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 88 the guarantee is 12. A higher floor is infeasible.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
73 & 24 & 35 & 4 & 6 & 2 & 13486BA9752\\
74 & 43 & 36 & 2 & 12 & 2 & 12478BA9563\\
75 & 39 & 36 & 2 & 10 & 2 & 14268BA9753\\
76 & 35 & 40 & 8 & 12 & 6 & 12468BA9735\\
77 & 12 & 39 & 4 & 7 & 1 & 13579BA8642\\
78 & 21 & 36 & 6 & 12 & 2 & 12487BA9653\\
79 & 7 & 35 & 2 & 9 & 2 & 12648BA9753\\
80 & 24 & 40 & 8 & 6 & 9 & 12568BA9734\\
81 & 2 & 35 & 2 & 8 & 2 & 12469BA8753\\
82 & 7 & 36 & 2 & 9 & 2 & 12486BA9753\\
84 & 2 & 36 & 2 & 0 & 2 & 12467BA9853\\
86 & 6 & 36 & 6 & 0 & 6 & 12476BA9853\\
87 & 1 & 29 & 1 & 6 & 1 & 1357BA98642\\
88 & 2 & 42 & 2 & 12 & 2 & 12468BA9753\\\bottomrule\end{tabular}\end{center}
There are 87 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 52 & 24 & 4 & 2 & B12468A9753\\
2 & 52 & 24 & 4 & 2 & 1B2468A9753\\
3 & 59 & 24 & 4 & 4 & 12B468A9753\\
4 & 73 & 24 & 5 & 2 & 148B26A9753\\
5 & 87 & 40 & 9 & 2 & 1248B6A9753\\
6 & 88 & 42 & 12 & 12 & 12468BA9735\\
7 & 74 & 32 & 8 & 8 & 124689BA753\\
8 & 62 & 24 & 4 & 21 & 12468A9B753\\
9 & 54 & 24 & 4 & 4 & 12468A97B53\\
10 & 52 & 24 & 4 & 2 & 12468A975B3\\
11 & 52 & 24 & 4 & 2 & 12468A9753B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 6. The loss from requiring the least favorable position is 8. To see the role of the target maximum, note that its position in $13542$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 4 & 1369B47A258\\
3 & 68 & 32 & 8 & 1 & 12469BA7835\\
4 & 80 & 40 & 12 & 2 & 12468BA9735\\
5 & 88 & 42 & 12 & 5 & 12468BA9753\\
6 & 88 & 42 & 12 & 4 & 12487BA9653\\
7 & 86 & 40 & 12 & 1 & 21487BA9653\\
8 & 80 & 40 & 3 & 1 & 321975BA864\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 4. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 88 & 0 & 0 & 0 & 0 & 0 & 0 & 10560\\
0 & $-$ & 88 & 66 & 0 & 0 & 0 & 0 & 0 & 14520\\
1 & + & 88 & 0 & 0 & 0 & 0 & 0 & 0 & 10560\\
1 & $-$ & 88 & 66 & 0 & 0 & 0 & 0 & 0 & 14520\\
2 & + & 88 & 0 & 0 & 0 & 0 & 0 & 0 & 10560\\
2 & $-$ & 88 & 66 & 0 & 0 & 0 & 0 & 0 & 14520\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 14520, realized by the word $12468BA9753$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 3344 & 1632 & 1808 & 11,11\\
3 & 26730 & 17658 & 18396 & 11,11\\
4 & 115456 & 86144 & 88224 & 11,11\\
5 & 357500 & 285000 & 289700 & 11,11\\
8 & 3829760 & 3345408 & 3372416 & 11,11\\
10 & 11770000 & 10580000 & 10642800 & 11,11\\
20 & 381920000 & 362640000 & 363477600 & 11,11\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12468BA9753$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 11. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1632,16026,52460,77910,54360,14520).
\]
\end{prop}

There are 36 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
11,11 & 1 & 0 & 0 & 0 & 0 & 0\\
6,11 & 3 & 240 & 705 & 878 & 486 & 96\\
5,11 & 1 & 240 & 723 & 922 & 525 & 108\\
10,11 & 1 & 176 & 562 & 780 & 498 & 120\\
4,11 & 1 & 244 & 746 & 968 & 564 & 120\\
9,11 & 1 & 240 & 750 & 1012 & 624 & 144\\
6,6 & 6 & 272 & 862 & 1204 & 780 & 192\\
5,6 & 3 & 368 & 1144 & 1520 & 915 & 204\\
5,5 & 1 & 288 & 927 & 1314 & 864 & 216\\
6,10 & 3 & 304 & 992 & 1392 & 894 & 216\\
4,6 & 3 & 320 & 1030 & 1428 & 906 & 216\\
4,5 & 1 & 294 & 984 & 1410 & 924 & 228\\
5,10 & 1 & 330 & 1074 & 1498 & 954 & 228\\
3,11 & 1 & 368 & 1162 & 1580 & 981 & 228\\
10,10 & 1 & 160 & 650 & 1100 & 840 & 240\\
4,4 & 1 & 192 & 726 & 1172 & 864 & 240\\
6,9 & 3 & 288 & 972 & 1416 & 948 & 240\\
4,10 & 1 & 374 & 1192 & 1634 & 1023 & 240\\\bottomrule\end{tabular}\end{center}\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
5,9 & 1 & 372 & 1194 & 1656 & 1053 & 252\\
9,10 & 1 & 276 & 966 & 1456 & 1008 & 264\\
4,9 & 1 & 378 & 1224 & 1710 & 1095 & 264\\
9,9 & 1 & 216 & 837 & 1374 & 1026 & 288\\
1,11 & 2 & 390 & 1284 & 1818 & 1179 & 288\\
3,6 & 3 & 344 & 1204 & 1808 & 1245 & 324\\
3,5 & 1 & 360 & 1260 & 1888 & 1296 & 336\\
3,4 & 1 & 310 & 1148 & 1802 & 1290 & 348\\
3,10 & 1 & 404 & 1378 & 2024 & 1365 & 348\\
3,9 & 1 & 366 & 1308 & 2002 & 1404 & 372\\
1,6 & 6 & 400 & 1409 & 2126 & 1470 & 384\\
1,5 & 2 & 426 & 1491 & 2232 & 1530 & 396\\
1,10 & 2 & 396 & 1422 & 2184 & 1536 & 408\\
1,4 & 2 & 408 & 1455 & 2218 & 1548 & 408\\
1,9 & 2 & 402 & 1461 & 2268 & 1611 & 432\\
3,3 & 1 & 264 & 1140 & 2000 & 1566 & 456\\
1,3 & 2 & 426 & 1608 & 2574 & 1878 & 516\\
1,1 & 3 & 352 & 1484 & 2568 & 1992 & 576\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 14325}\label{t14325}\markright{\normalfont\small\color{ink}Pattern 14325\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $14325$ at length eleven,
\[
       (M_0,M_1,M_2)=(140,70,9).
\]
Exactly 36 permutations attain $M_2$. Among these the greatest initial count is 90. It is attained by $123876549AB$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 50 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 9.

The symmetry class is
\[
 14325,\quad 52341 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $432$, $5$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $432$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 3214\\
2 & 4 & 1324\\
3 & 3 & 1324\\
4 & 2 & 1324\\
5 & 5 & 1432\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,4,5,6,9 of the permutation $123876549AB$ have values 1,8,7,6,9. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=123876549AB$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,52){\color{black!50}\circle*{4}}\put(87,117){\color{accent}\circle*{8}}\put(107,104){\color{accent}\circle*{8}}\put(127,91){\color{accent}\circle*{8}}\put(147,78){\color{black!50}\circle*{4}}\put(167,65){\color{black!50}\circle*{4}}\put(187,130){\color{accent}\circle*{8}}\put(207,143){\color{black!50}\circle*{4}}\put(227,156){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & 8 & 7 & 6 & 5 & 4 & 9 & A & B\\
$a_i$ & 30 & 30 & 30 & 54 & 54 & 54 & 54 & 54 & 30 & 30 & 30\\
Left & 60 & 60 & 60 & 36 & 36 & 36 & 36 & 36 & 60 & 60 & 60\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 540. The worst single deletion leaves 36 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 30 & 30 & 24 & 24 & 24 & 24 & 24 & 40 & 40 & 40\\
2 &  & 30 & 24 & 24 & 24 & 24 & 24 & 40 & 40 & 40\\
3 &  &  & 24 & 24 & 24 & 24 & 24 & 40 & 40 & 40\\
4 &  &  &  & 9 & 9 & 9 & 9 & 24 & 24 & 24\\
5 &  &  &  &  & 9 & 9 & 9 & 24 & 24 & 24\\
6 &  &  &  &  &  & 9 & 9 & 24 & 24 & 24\\
7 &  &  &  &  &  &  & 9 & 24 & 24 & 24\\
8 &  &  &  &  &  &  &  & 24 & 24 & 24\\
9 &  &  &  &  &  &  &  &  & 30 & 30\\
10 &  &  &  &  &  &  &  &  &  & 30\\\bottomrule\end{tabular}\end{center}
The least entry is 9, attained by 10 pairs. For example deleting positions 4 and 5 kills 54 and 54 copies respectively, with 27 counted in both lists. Thus
\[
                90-54-54+27=9 .
\]
The pair array has sum 1350. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 90/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(9,10)$\quad $(24,30)$\quad $(30,6)$\quad $(40,9)$\end{center}
The variance is $10458/121$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 140/11\rfloor=76$ and $\lfloor15\cdot 140/55\rfloor=38$ once the ordinary maximum has been computed. The respective differences from the true optima are 6 and 29. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 4 & 1 & 0 & 720 & 0 & 720\\
7 & 10 & 1 & 0 & 5040 & 0 & 5040\\
8 & 20 & 5 & 4 & 4 & 0 & 40320\\
9 & 40 & 8 & 16 & 4 & 0 & 362880\\
10 & 80 & 4 & 40 & 4 & 4 & 4\\
11 & 140 & 4 & 70 & 4 & 9 & 36\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 14325 & 14325 & 14325\\
6 & 154326 & 154326 & 154326\\
7 & 1654327 & 1654327 & 1654327\\
8 & 12765438 & 12654378 & 12765438\\
9 & 127654389 & 127654389 & 127654389\\
10 & 128765439A & 128765439A & 126543987A\\
11 & 129876543AB & 129876543AB & 123876549AB\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
140 & 0 & 4 & 129876543AB\\
90 & 9 & 36 & 123876549AB\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 90 the guarantee is 9. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
88 & 144 & 42 & 32 & 0 & 144 & 127896543AB\\
90 & 252 & 44 & 16 & 9 & 36 & 123876549AB\\
91 & 8 & 0 & 8 & 0 & 8 & 13A9876542B\\
92 & 132 & 46 & 24 & 0 & 132 & 125987643AB\\
94 & 32 & 46 & 32 & 0 & 32 & 126987543AB\\
95 & 8 & 40 & 8 & 0 & 8 & 13987654A2B\\
96 & 120 & 42 & 120 & 0 & 120 & 123897654AB\\
100 & 132 & 48 & 88 & 0 & 132 & 124987653AB\\
104 & 40 & 52 & 40 & 0 & 40 & 127986543AB\\
105 & 12 & 0 & 12 & 0 & 12 & 123A987654B\\
110 & 16 & 40 & 16 & 0 & 16 & 12987654A3B\\
112 & 4 & 0 & 4 & 0 & 4 & 12A9876543B\\
120 & 48 & 60 & 48 & 0 & 48 & 123987654AB\\
140 & 4 & 70 & 4 & 0 & 4 & 129876543AB\\\bottomrule\end{tabular}\end{center}
There are 100 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 80 & 40 & 4 & 4 & B126543987A\\
2 & 80 & 40 & 4 & 4 & 1B26543987A\\
3 & 80 & 40 & 4 & 4 & 12B6543987A\\
4 & 80 & 40 & 4 & 4 & 126B543987A\\
5 & 80 & 40 & 5 & 2 & 1432B87659A\\
6 & 82 & 40 & 5 & 2 & 14328B7659A\\
7 & 88 & 42 & 5 & 2 & 143287B659A\\
8 & 100 & 48 & 6 & 12 & 1238765B49A\\
9 & 120 & 60 & 9 & 12 & 12387654B9A\\
10 & 140 & 70 & 9 & 12 & 123876549BA\\
11 & 140 & 70 & 9 & 12 & 123876549AB\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 9, 10, 11. The loss from requiring the least favorable position is 5. To see the role of the target maximum, note that its position in $14325$ is 5. If an occurrence uses the host maximum, it must therefore use 4 earlier and 0 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{4}\binom{11-i}{0}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 1 & 147A369258B\\
3 & 80 & 32 & 4 & 4 & 125948376AB\\
4 & 100 & 48 & 9 & 1 & 123876549AB\\
5 & 120 & 60 & 9 & 8 & 123876549BA\\
6 & 140 & 70 & 9 & 18 & 12387654BA9\\
7 & 140 & 70 & 9 & 8 & 13287654BA9\\
8 & 140 & 70 & 9 & 1 & 32187654BA9\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 4. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 140 & 0 & 0 & 0 & 0 & 0 & 0 & 16800\\
0 & $-$ & 140 & 168 & 0 & 46 & 0 & 0 & 0 & 27800\\
1 & + & 140 & 0 & 0 & 0 & 0 & 0 & 0 & 16800\\
1 & $-$ & 140 & 168 & 0 & 46 & 0 & 0 & 0 & 27800\\
2 & + & 90 & 0 & 0 & 0 & 0 & 0 & 0 & 10800\\
2 & $-$ & 90 & 180 & 0 & 95 & 0 & 0 & 0 & 23500\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 27800, realized by the word $129876543AB$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 5824 & 2912 & 2912 & 2,2\\
3 & 48042 & 31995 & 31995 & 2,2\\
4 & 210816 & 157792 & 157900 & 2,2\\
5 & 659000 & 525975 & 526470 & 2,2\\
8 & 7160832 & 6252160 & 6258280 & 2,2\\
10 & 22112000 & 19862400 & 19880040 & 2,2\\
20 & 724336000 & 687317600 & 687693980 & 2,2\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $129876543AB$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 2. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2912,29083,96714,145672,102920,27800).
\]
\end{prop}

There are 9 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
2,2 & 2 & 0 & 0 & 0 & 0 & 0\\
2,10 & 1 & 364 & 891 & 866 & 295 & 0\\
1,2 & 2 & 0 & 0 & 108 & 171 & 72\\
1,10 & 2 & 364 & 943 & 1042 & 491 & 72\\
1,1 & 2 & 0 & 27 & 234 & 342 & 144\\
1,11 & 1 & 364 & 995 & 1218 & 687 & 144\\
2,3 & 14 & 520 & 1760 & 2652 & 1859 & 496\\
1,3 & 14 & 520 & 1812 & 2828 & 2055 & 568\\
3,3 & 28 & 608 & 2431 & 4226 & 3346 & 992\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 14352}\label{t14352}\markright{\normalfont\small\color{ink}Pattern 14352\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $14352$ at length eleven,
\[
       (M_0,M_1,M_2)=(80,40,5).
\]
Exactly 14 permutations attain $M_2$. Among these the greatest initial count is 56. It is attained by $143987A6B52$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 24 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 5.

The symmetry class is
\[
 14352,\quad 15324,\quad 24315,\quad 25341,\quad 41325,\quad 42351,\quad 51342,\quad 52314 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $43$, $5$, $2$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $43$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 3241\\
2 & 4 & 1342\\
3 & 3 & 1342\\
4 & 5 & 1432\\
5 & 2 & 1324\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,3,4,11 of the permutation $143987A6B52$ have values 1,4,3,9,2. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=143987A6B52$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,65){\color{accent}\circle*{8}}\put(67,52){\color{accent}\circle*{8}}\put(87,130){\color{accent}\circle*{8}}\put(107,117){\color{black!50}\circle*{4}}\put(127,104){\color{black!50}\circle*{4}}\put(147,143){\color{black!50}\circle*{4}}\put(167,91){\color{black!50}\circle*{4}}\put(187,156){\color{black!50}\circle*{4}}\put(207,78){\color{black!50}\circle*{4}}\put(227,39){\color{accent}\circle*{8}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 4 & 3 & 9 & 8 & 7 & A & 6 & B & 5 & 2\\
$a_i$ & 30 & 20 & 20 & 27 & 27 & 27 & 26 & 26 & 29 & 31 & 17\\
Left & 26 & 36 & 36 & 29 & 29 & 29 & 30 & 30 & 27 & 25 & 39\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 336. The worst single deletion leaves 25 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 13 & 13 & 12 & 12 & 12 & 12 & 12 & 12 & 6 & 26\\
2 &  & 23 & 17 & 17 & 17 & 18 & 18 & 15 & 16 & 26\\
3 &  &  & 17 & 17 & 17 & 18 & 18 & 15 & 16 & 26\\
4 &  &  &  & 13 & 13 & 17 & 13 & 12 & 13 & 18\\
5 &  &  &  &  & 13 & 17 & 13 & 12 & 13 & 18\\
6 &  &  &  &  &  & 17 & 13 & 12 & 13 & 18\\
7 &  &  &  &  &  &  & 17 & 5 & 11 & 18\\
8 &  &  &  &  &  &  &  & 17 & 11 & 18\\
9 &  &  &  &  &  &  &  &  & 17 & 18\\
10 &  &  &  &  &  &  &  &  &  & 9\\\bottomrule\end{tabular}\end{center}
The least entry is 5, attained by one pair. For example deleting positions 7 and 9 kills 26 and 29 copies respectively, with 4 counted in both lists. Thus
\[
                56-26-29+4=5 .
\]
The pair array has sum 840. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 56/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(5,1)$\quad $(6,1)$\quad $(9,1)$\quad $(11,2)$\\$(12,9)$\quad $(13,11)$\quad $(15,2)$\quad $(16,2)$\\$(17,12)$\quad $(18,10)$\quad $(23,1)$\quad $(26,3)$\end{center}
The variance is $10306/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 80/11\rfloor=43$ and $\lfloor15\cdot 80/55\rfloor=21$ once the ordinary maximum has been computed. The respective differences from the true optima are 3 and 16. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 6 & 8 & 0 & 5040 & 0 & 5040\\
8 & 13 & 1 & 2 & 6 & 0 & 40320\\
9 & 26 & 2 & 8 & 8 & 0 & 362880\\
10 & 48 & 8 & 24 & 8 & 2 & 11\\
11 & 80 & 12 & 40 & 8 & 5 & 14\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 14352 & 14352 & 14352\\
6 & 154362 & 154362 & 154362\\
7 & 1265473 & 1265473 & 1265473\\
8 & 16547382 & 12657483 & 16547382\\
9 & 127658493 & 127658934 & 127658493\\
10 & 1287659A34 & 1287659A34 & 1265984A73\\
11 & 1298765AB34 & 1298765AB34 & 143987A6B52\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
80 & 0 & 12 & 1298765AB34\\
60 & 3 & 6 & 1238796A5B4\\
56 & 5 & 1 & 143987A6B52\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 56 the guarantee is 5. Raising the floor by one reduces the guarantee immediately to 3.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
58 & 352 & 28 & 24 & 0 & 352 & 1276598B4A3\\
59 & 36 & 24 & 16 & 3 & 2 & 12765A94B83\\
60 & 878 & 30 & 8 & 3 & 6 & 1238796A5B4\\
62 & 120 & 30 & 8 & 0 & 120 & 1278659A4B3\\
63 & 32 & 27 & 12 & 0 & 32 & 123876A95B4\\
64 & 164 & 32 & 64 & 0 & 164 & 127865A94B3\\
66 & 88 & 30 & 36 & 0 & 88 & 1239876B5A4\\
68 & 58 & 34 & 20 & 0 & 58 & 12876594AB3\\
69 & 18 & 27 & 12 & 0 & 18 & 1239876A5B4\\
70 & 44 & 35 & 8 & 0 & 44 & 1287659B4A3\\
72 & 122 & 36 & 112 & 0 & 122 & 1239876AB45\\
74 & 14 & 37 & 4 & 0 & 14 & 128765A94B3\\
76 & 8 & 38 & 4 & 0 & 8 & 128765A9B34\\
80 & 12 & 40 & 8 & 0 & 12 & 1298765AB34\\\bottomrule\end{tabular}\end{center}
There are 72 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 48 & 24 & 2 & 11 & B1265984A73\\
2 & 48 & 24 & 2 & 11 & 1B265984A73\\
3 & 48 & 24 & 2 & 11 & 12B65984A73\\
4 & 48 & 24 & 2 & 14 & 126B5984A73\\
5 & 56 & 24 & 2 & 42 & 1265B4983A7\\
6 & 66 & 30 & 4 & 11 & 14387B96A25\\
7 & 76 & 36 & 5 & 6 & 143987B5A62\\
8 & 80 & 40 & 5 & 6 & 143987AB562\\
9 & 80 & 40 & 5 & 2 & 143987A5B62\\
10 & 74 & 26 & 4 & 12 & 125498A37B6\\
11 & 48 & 24 & 2 & 11 & 1265984A73B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 7, 8, 9. The loss from requiring the least favorable position is 3. To see the role of the target maximum, note that its position in $14352$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 1 & 147A369B258\\
3 & 64 & 32 & 3 & 9 & 1237A69B584\\
4 & 74 & 37 & 4 & 26 & 125498A37B6\\
5 & 80 & 40 & 5 & 4 & 143987AB562\\
6 & 80 & 40 & 5 & 9 & 143987A5B62\\
7 & 80 & 40 & 5 & 1 & 143987BA652\\
8 & 80 & 40 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 5. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
0 & $-$ & 80 & 44 & 0 & 0 & 0 & 0 & 0 & 12240\\
1 & + & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
1 & $-$ & 80 & 44 & 0 & 0 & 0 & 0 & 0 & 12240\\
2 & + & 56 & 0 & 0 & 0 & 0 & 0 & 0 & 6720\\
2 & $-$ & 56 & 55 & 0 & 0 & 0 & 0 & 0 & 10020\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 12240, realized by the word $1298765AB34$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 2912 & 1440 & 1440 & 8,8\\
3 & 23004 & 15120 & 15192 & 8,8\\
4 & 98816 & 73216 & 73536 & 8,8\\
5 & 305000 & 241500 & 242400 & 8,8\\
8 & 3252224 & 2826240 & 2833152 & 8,8\\
10 & 9980000 & 8932000 & 8949600 & 8,8\\
20 & 322880000 & 305856000 & 306158400 & 8,8\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $1298765AB34$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 8. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1440,13680,44416,65772,45840,12240).
\]
\end{prop}

There are 11 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
8,8 & 1 & 0 & 0 & 0 & 0 & 0\\
8,9 & 1 & 0 & 72 & 176 & 156 & 48\\
1,8 & 4 & 180 & 540 & 676 & 372 & 72\\
9,9 & 1 & 0 & 108 & 296 & 288 & 96\\
1,9 & 4 & 192 & 618 & 844 & 522 & 120\\
1,1 & 6 & 16 & 200 & 480 & 444 & 144\\
1,10 & 4 & 198 & 657 & 928 & 597 & 144\\
3,8 & 5 & 288 & 1080 & 1712 & 1236 & 336\\
3,9 & 5 & 304 & 1172 & 1896 & 1392 & 384\\
1,3 & 20 & 312 & 1218 & 1988 & 1470 & 408\\
3,3 & 15 & 384 & 1668 & 2936 & 2304 & 672\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 14523}\label{t14523}\markright{\normalfont\small\color{ink}Pattern 14523\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $14523$ at length eleven,
\[
       (M_0,M_1,M_2)=(120,60,18).
\]
Exactly 6 permutations attain $M_2$. Among these the greatest initial count is 108. It is attained by $12389AB4567$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 12 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 18.

The symmetry class is
\[
 14523,\quad 32541,\quad 34125,\quad 52143 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $45$, $23$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $45$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 3412\\
2 & 4 & 1423\\
3 & 5 & 1423\\
4 & 2 & 1342\\
5 & 3 & 1342\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,4,5,8,9 of the permutation $12389AB4567$ have values 1,8,9,4,5. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=12389AB4567$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,52){\color{black!50}\circle*{4}}\put(87,117){\color{accent}\circle*{8}}\put(107,130){\color{accent}\circle*{8}}\put(127,143){\color{black!50}\circle*{4}}\put(147,156){\color{black!50}\circle*{4}}\put(167,65){\color{accent}\circle*{8}}\put(187,78){\color{accent}\circle*{8}}\put(207,91){\color{black!50}\circle*{4}}\put(227,104){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & 8 & 9 & A & B & 4 & 5 & 6 & 7\\
$a_i$ & 36 & 36 & 36 & 54 & 54 & 54 & 54 & 54 & 54 & 54 & 54\\
Left & 72 & 72 & 72 & 54 & 54 & 54 & 54 & 54 & 54 & 54 & 54\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 648. The worst single deletion leaves 54 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
2 &  & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
3 &  &  & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
4 &  &  &  & 18 & 18 & 18 & 27 & 27 & 27 & 27\\
5 &  &  &  &  & 18 & 18 & 27 & 27 & 27 & 27\\
6 &  &  &  &  &  & 18 & 27 & 27 & 27 & 27\\
7 &  &  &  &  &  &  & 27 & 27 & 27 & 27\\
8 &  &  &  &  &  &  &  & 18 & 18 & 18\\
9 &  &  &  &  &  &  &  &  & 18 & 18\\
10 &  &  &  &  &  &  &  &  &  & 18\\\bottomrule\end{tabular}\end{center}
The least entry is 18, attained by 12 pairs. For example deleting positions 4 and 5 kills 54 and 54 copies respectively, with 18 counted in both lists. Thus
\[
                108-54-54+18=18 .
\]
The pair array has sum 1620. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 108/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(18,12)$\quad $(27,16)$\quad $(36,27)$\end{center}
The variance is $31104/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 120/11\rfloor=65$ and $\lfloor15\cdot 120/55\rfloor=32$ once the ordinary maximum has been computed. The respective differences from the true optima are 5 and 14. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 2 & 0 & 720 & 0 & 720\\
7 & 9 & 1 & 0 & 5040 & 0 & 5040\\
8 & 18 & 4 & 6 & 2 & 0 & 40320\\
9 & 36 & 5 & 12 & 4 & 0 & 362880\\
10 & 72 & 2 & 36 & 2 & 2 & 6\\
11 & 120 & 4 & 60 & 4 & 18 & 6\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 14523 & 14523 & 14523\\
6 & 145623 & 145623 & 145623\\
7 & 1567234 & 1567234 & 1567234\\
8 & 12678345 & 12678345 & 12678345\\
9 & 126789345 & 126789345 & 126789345\\
10 & 12789A3456 & 12789A3456 & 12589A3467\\
11 & 12789AB3456 & 12789AB3456 & 12389AB4567\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
120 & 0 & 4 & 12789AB3456\\
108 & 18 & 6 & 12389AB4567\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 108 the guarantee is 18. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
74 & 80 & 36 & 8 & 0 & 80 & 12589AB3647\\
75 & 134 & 31 & 4 & 3 & 4 & 1269AB34758\\
76 & 18 & 24 & 16 & 0 & 18 & 12689AB3547\\
78 & 182 & 36 & 36 & 6 & 4 & 23891AB4567\\
80 & 168 & 40 & 6 & 0 & 168 & 12789A34B56\\
81 & 104 & 41 & 2 & 9 & 14 & 12379AB4568\\
82 & 6 & 40 & 4 & 6 & 4 & 13892AB4567\\
84 & 148 & 42 & 20 & 0 & 148 & 126789BA345\\
86 & 12 & 42 & 12 & 6 & 4 & 12589AB3467\\
90 & 138 & 42 & 20 & 12 & 12 & 12489AB3567\\
96 & 48 & 48 & 36 & 0 & 48 & 12689AB3457\\
100 & 13 & 40 & 12 & 0 & 13 & 12789AB3465\\
108 & 22 & 54 & 22 & 18 & 6 & 12389AB4567\\
120 & 4 & 60 & 4 & 0 & 4 & 12789AB3456\\\bottomrule\end{tabular}\end{center}
There are 88 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 72 & 36 & 2 & 6 & B12589A3467\\
2 & 72 & 36 & 2 & 6 & 1B2589A3467\\
3 & 72 & 36 & 6 & 6 & 19B2378A456\\
4 & 84 & 36 & 9 & 4 & 12AB3789456\\
5 & 100 & 48 & 9 & 6 & 123AB789456\\
6 & 120 & 60 & 9 & 16 & 1239AB67845\\
7 & 120 & 60 & 18 & 6 & 12389AB4567\\
8 & 96 & 44 & 9 & 6 & 12389A4B567\\
9 & 80 & 36 & 5 & 2 & 12589A34B67\\
10 & 72 & 36 & 2 & 6 & 12589A346B7\\
11 & 72 & 36 & 2 & 6 & 12589A3467B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 7. The loss from requiring the least favorable position is 16. To see the role of the target maximum, note that its position in $14523$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 120 & 60 & 18 & 1 & 12389AB4567\\
2 & 120 & 60 & 18 & 4 & 13289AB4567\\
3 & 108 & 54 & 18 & 1 & 32189AB4567\\
4 & 96 & 48 & 9 & 4 & 32189A4B567\\
5 & 80 & 36 & 4 & 1 & 21893AB5476\\
6 & 64 & 32 & 3 & 2 & 3219A6B7485\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 1. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 120 & 140 & 40 & 0 & 0 & 0 & 0 & 24000\\
0 & $-$ & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
1 & + & 120 & 140 & 40 & 0 & 0 & 0 & 0 & 24000\\
1 & $-$ & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
2 & + & 108 & 144 & 48 & 0 & 0 & 0 & 0 & 23040\\
2 & $-$ & 108 & 0 & 0 & 0 & 0 & 0 & 0 & 12960\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 24000, realized by the word $12789AB3456$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 5040 & 2520 & 2520 & 1,1\\
3 & 41580 & 27720 & 27720 & 1,1\\
4 & 182400 & 136800 & 136800 & 1,1\\
5 & 570000 & 456000 & 456000 & 1,1\\
8 & 6190080 & 5416320 & 5416320 & 1,1\\
10 & 19110000 & 17199000 & 17199000 & 1,1\\
20 & 625680000 & 594396000 & 594396000 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12789AB3456$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2520,25200,83880,126240,89040,24000).
\]
\end{prop}

There are 5 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 3 & 0 & 0 & 0 & 0 & 0\\
8,8 & 10 & 180 & 450 & 440 & 150 & 0\\
1,8 & 8 & 315 & 840 & 855 & 300 & 0\\
1,3 & 30 & 504 & 1806 & 2724 & 1866 & 480\\
3,3 & 15 & 616 & 2552 & 4360 & 3348 & 960\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 14532}\label{t14532}\markright{\normalfont\small\color{ink}Pattern 14532\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $14532$ at length eleven,
\[
       (M_0,M_1,M_2)=(120,60,18).
\]
Exactly 6 permutations attain $M_2$. Among these the greatest initial count is 108. It is attained by $12389AB7654$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 12 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 18.

The symmetry class is
\[
 14532,\quad 15423,\quad 23541,\quad 32451,\quad 34215,\quad 43125,\quad 51243,\quad 52134 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $45$, $32$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $45$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 3421\\
2 & 4 & 1432\\
3 & 5 & 1432\\
4 & 3 & 1342\\
5 & 2 & 1342\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,4,5,8,9 of the permutation $12389AB7654$ have values 1,8,9,7,6. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=12389AB7654$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,52){\color{black!50}\circle*{4}}\put(87,117){\color{accent}\circle*{8}}\put(107,130){\color{accent}\circle*{8}}\put(127,143){\color{black!50}\circle*{4}}\put(147,156){\color{black!50}\circle*{4}}\put(167,104){\color{accent}\circle*{8}}\put(187,91){\color{accent}\circle*{8}}\put(207,78){\color{black!50}\circle*{4}}\put(227,65){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & 8 & 9 & A & B & 7 & 6 & 5 & 4\\
$a_i$ & 36 & 36 & 36 & 54 & 54 & 54 & 54 & 54 & 54 & 54 & 54\\
Left & 72 & 72 & 72 & 54 & 54 & 54 & 54 & 54 & 54 & 54 & 54\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 648. The worst single deletion leaves 54 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
2 &  & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
3 &  &  & 36 & 36 & 36 & 36 & 36 & 36 & 36 & 36\\
4 &  &  &  & 18 & 18 & 18 & 27 & 27 & 27 & 27\\
5 &  &  &  &  & 18 & 18 & 27 & 27 & 27 & 27\\
6 &  &  &  &  &  & 18 & 27 & 27 & 27 & 27\\
7 &  &  &  &  &  &  & 27 & 27 & 27 & 27\\
8 &  &  &  &  &  &  &  & 18 & 18 & 18\\
9 &  &  &  &  &  &  &  &  & 18 & 18\\
10 &  &  &  &  &  &  &  &  &  & 18\\\bottomrule\end{tabular}\end{center}
The least entry is 18, attained by 12 pairs. For example deleting positions 4 and 5 kills 54 and 54 copies respectively, with 18 counted in both lists. Thus
\[
                108-54-54+18=18 .
\]
The pair array has sum 1620. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 108/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(18,12)$\quad $(27,16)$\quad $(36,27)$\end{center}
The variance is $31104/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 120/11\rfloor=65$ and $\lfloor15\cdot 120/55\rfloor=32$ once the ordinary maximum has been computed. The respective differences from the true optima are 5 and 14. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 2 & 0 & 720 & 0 & 720\\
7 & 9 & 1 & 0 & 5040 & 0 & 5040\\
8 & 18 & 4 & 6 & 2 & 0 & 40320\\
9 & 36 & 5 & 12 & 10 & 0 & 362880\\
10 & 72 & 2 & 36 & 2 & 3 & 7\\
11 & 120 & 4 & 60 & 4 & 18 & 6\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 14532 & 14532 & 14532\\
6 & 145632 & 145632 & 145632\\
7 & 1567432 & 1567432 & 1567432\\
8 & 12678543 & 12678543 & 12678543\\
9 & 126789543 & 126789543 & 126789543\\
10 & 12789A6543 & 12789A6543 & 12589A7643\\
11 & 12789AB6543 & 12789AB6543 & 12389AB7654\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
120 & 0 & 4 & 12789AB6543\\
108 & 18 & 6 & 12389AB7654\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 108 the guarantee is 18. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
88 & 44 & 44 & 2 & 0 & 44 & 12689AB5743\\
90 & 181 & 44 & 2 & 12 & 12 & 12489AB7653\\
91 & 1 & 0 & 1 & 0 & 1 & 1789AB64532\\
92 & 30 & 46 & 4 & 0 & 30 & 12789BA5643\\
93 & 9 & 45 & 2 & 3 & 2 & 1269AB87543\\
94 & 8 & 46 & 8 & 0 & 8 & 1279AB86453\\
96 & 50 & 48 & 22 & 0 & 50 & 12789B6A543\\
100 & 19 & 48 & 8 & 0 & 19 & 12789AB6453\\
102 & 10 & 51 & 4 & 0 & 10 & 12689AB7543\\
104 & 6 & 52 & 6 & 0 & 6 & 1278AB96543\\
108 & 22 & 54 & 22 & 18 & 6 & 12389AB7654\\
110 & 2 & 55 & 2 & 0 & 2 & 1289AB75643\\
114 & 2 & 57 & 2 & 0 & 2 & 1289AB67543\\
120 & 4 & 60 & 4 & 0 & 4 & 12789AB6543\\\bottomrule\end{tabular}\end{center}
There are 102 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 72 & 36 & 3 & 7 & B12589A7643\\
2 & 72 & 36 & 3 & 7 & 1B2589A7643\\
3 & 72 & 36 & 4 & 1 & 1AB32789654\\
4 & 84 & 36 & 6 & 6 & 12AB3789654\\
5 & 100 & 48 & 9 & 6 & 123AB789654\\
6 & 120 & 60 & 9 & 30 & 12389B7A654\\
7 & 120 & 60 & 18 & 6 & 12389AB7654\\
8 & 102 & 46 & 9 & 6 & 12389A7B654\\
9 & 84 & 36 & 9 & 6 & 12389A76B54\\
10 & 72 & 36 & 3 & 7 & 12589A764B3\\
11 & 72 & 36 & 3 & 7 & 12589A7643B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 7. The loss from requiring the least favorable position is 15. To see the role of the target maximum, note that its position in $14532$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 80 & 40 & 1 & 1 & 147AB369258\\
3 & 102 & 48 & 6 & 6 & 1238AB79564\\
4 & 120 & 60 & 18 & 1 & 12389AB7654\\
5 & 120 & 60 & 18 & 4 & 13289AB7654\\
6 & 120 & 60 & 18 & 1 & 32189AB7654\\
7 & 100 & 48 & 9 & 5 & 2193A7B8654\\
8 & 80 & 40 & 3 & 1 & 321A86B9754\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 4. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 120 & 68 & 0 & 0 & 0 & 0 & 0 & 18480\\
0 & $-$ & 120 & 80 & 0 & 0 & 0 & 0 & 0 & 19200\\
1 & + & 120 & 68 & 0 & 0 & 0 & 0 & 0 & 18480\\
1 & $-$ & 120 & 80 & 0 & 0 & 0 & 0 & 0 & 19200\\
2 & + & 108 & 84 & 0 & 0 & 0 & 0 & 0 & 18000\\
2 & $-$ & 108 & 72 & 0 & 0 & 0 & 0 & 0 & 17280\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 19200, realized by the word $12789AB6543$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 4480 & 2240 & 2240 & 1,1\\
3 & 35640 & 23760 & 23760 & 1,1\\
4 & 153600 & 115200 & 115200 & 1,1\\
5 & 475000 & 380000 & 380000 & 1,1\\
8 & 5079040 & 4444160 & 4444160 & 1,1\\
10 & 15600000 & 14040000 & 14040000 & 1,1\\
20 & 505600000 & 480320000 & 480320000 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12789AB6543$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2240,21520,69920,103440,72000,19200).
\]
\end{prop}

There are 6 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 3 & 0 & 0 & 0 & 0 & 0\\
8,8 & 10 & 160 & 380 & 360 & 120 & 0\\
1,8 & 8 & 280 & 710 & 700 & 240 & 0\\
1,3 & 30 & 448 & 1532 & 2248 & 1512 & 384\\
3,3 & 5 & 448 & 1928 & 3376 & 2640 & 768\\
3,4 & 10 & 560 & 2212 & 3656 & 2736 & 768\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 15342}\label{t15342}\markright{\normalfont\small\color{ink}Pattern 15342\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $15342$ at length eleven,
\[
       (M_0,M_1,M_2)=(84,42,9).
\]
Exactly 30 permutations attain $M_2$. Among these the greatest initial count is 69. It is attained by $123AB789564$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 15 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 9.

The symmetry class is
\[
 15342,\quad 24351,\quad 42315,\quad 51324 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $5$, $34$, $2$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $34$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 4231\\
2 & 5 & 1342\\
3 & 3 & 1432\\
4 & 4 & 1432\\
5 & 2 & 1423\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,4,6,7,9 of the permutation $123AB789564$ have values 1,A,7,8,5. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=123AB789564$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,52){\color{black!50}\circle*{4}}\put(87,143){\color{accent}\circle*{8}}\put(107,156){\color{black!50}\circle*{4}}\put(127,104){\color{accent}\circle*{8}}\put(147,117){\color{accent}\circle*{8}}\put(167,130){\color{black!50}\circle*{4}}\put(187,78){\color{accent}\circle*{8}}\put(207,91){\color{black!50}\circle*{4}}\put(227,65){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & A & B & 7 & 8 & 9 & 5 & 6 & 4\\
$a_i$ & 23 & 23 & 23 & 30 & 30 & 39 & 39 & 39 & 33 & 33 & 33\\
Left & 46 & 46 & 46 & 39 & 39 & 30 & 30 & 30 & 36 & 36 & 36\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 414. The worst single deletion leaves 30 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 23 & 23 & 26 & 26 & 20 & 20 & 20 & 24 & 24 & 24\\
2 &  & 23 & 26 & 26 & 20 & 20 & 20 & 24 & 24 & 24\\
3 &  &  & 26 & 26 & 20 & 20 & 20 & 24 & 24 & 24\\
4 &  &  &  & 9 & 18 & 18 & 18 & 18 & 18 & 18\\
5 &  &  &  &  & 18 & 18 & 18 & 18 & 18 & 18\\
6 &  &  &  &  &  & 9 & 9 & 12 & 12 & 12\\
7 &  &  &  &  &  &  & 9 & 12 & 12 & 12\\
8 &  &  &  &  &  &  &  & 12 & 12 & 12\\
9 &  &  &  &  &  &  &  &  & 18 & 18\\
10 &  &  &  &  &  &  &  &  &  & 18\\\bottomrule\end{tabular}\end{center}
The least entry is 9, attained by 4 pairs. For example deleting positions 4 and 5 kills 30 and 30 copies respectively, with 0 counted in both lists. Thus
\[
                69-30-30+0=9 .
\]
The pair array has sum 1035. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 69/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(9,4)$\quad $(12,9)$\quad $(18,15)$\quad $(20,9)$\\$(23,3)$\quad $(24,9)$\quad $(26,6)$\end{center}
The variance is $15732/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 84/11\rfloor=45$ and $\lfloor15\cdot 84/55\rfloor=22$ once the ordinary maximum has been computed. The respective differences from the true optima are 3 and 13. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 6 & 8 & 0 & 5040 & 0 & 5040\\
8 & 13 & 2 & 4 & 2 & 0 & 40320\\
9 & 26 & 4 & 8 & 8 & 0 & 362880\\
10 & 48 & 10 & 24 & 8 & 1 & 60\\
11 & 84 & 8 & 42 & 8 & 9 & 30\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 15342 & 15342 & 15342\\
6 & 163452 & 163452 & 163452\\
7 & 1274563 & 1274563 & 1274563\\
8 & 18567342 & 12867453 & 18567342\\
9 & 129678453 & 128956734 & 129678453\\
10 & 129A567834 & 129A567834 & 12A5978463\\
11 & 12AB6789453 & 12AB6789453 & 123AB789564\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
84 & 0 & 8 & 12AB6789453\\
69 & 9 & 24 & 123AB789564\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 69 the guarantee is 9. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
62 & 216 & 30 & 8 & 6 & 4 & 12A4B789563\\
63 & 30 & 31 & 2 & 3 & 4 & 12A5B789463\\
64 & 312 & 32 & 152 & 6 & 4 & 12B49A67853\\
65 & 8 & 23 & 8 & 0 & 8 & 13B9A567824\\
66 & 162 & 32 & 16 & 0 & 162 & 129AB678453\\
67 & 8 & 29 & 4 & 3 & 4 & 12B5A789463\\
68 & 185 & 34 & 80 & 0 & 185 & 12AB4678953\\
69 & 36 & 30 & 24 & 9 & 24 & 123AB789564\\
70 & 52 & 34 & 8 & 0 & 52 & 12AB6894573\\
72 & 138 & 36 & 96 & 0 & 138 & 123AB678945\\
74 & 16 & 36 & 16 & 0 & 16 & 12AB5789463\\
78 & 14 & 38 & 2 & 0 & 14 & 12AB7894563\\
80 & 8 & 40 & 8 & 0 & 8 & 12AB5678934\\
84 & 8 & 42 & 8 & 0 & 8 & 12AB6789453\\\bottomrule\end{tabular}\end{center}
There are 76 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 48 & 24 & 1 & 60 & B1295A78463\\
2 & 68 & 24 & 6 & 6 & 1B23A789564\\
3 & 84 & 42 & 8 & 6 & 12B3A789564\\
4 & 84 & 42 & 9 & 24 & 123B9A67845\\
5 & 72 & 36 & 9 & 6 & 123AB789564\\
6 & 60 & 28 & 6 & 6 & 123A7B89564\\
7 & 54 & 24 & 2 & 26 & 128574B9A63\\
8 & 50 & 24 & 1 & 79 & 1295A78B463\\
9 & 48 & 24 & 1 & 60 & 1295A784B63\\
10 & 48 & 24 & 1 & 60 & 1295A7846B3\\
11 & 48 & 24 & 1 & 60 & 1295A78463B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 4, 5. The loss from requiring the least favorable position is 8. To see the role of the target maximum, note that its position in $15342$ is 2. If an occurrence uses the host maximum, it must therefore use 1 earlier and 3 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{1}\binom{11-i}{3}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 80 & 40 & 0 & 152637 & 12345678BA9\\
3 & 84 & 42 & 9 & 2 & 123AB789564\\
4 & 84 & 42 & 9 & 11 & 123B9A67854\\
5 & 84 & 42 & 9 & 14 & 132B9A67854\\
6 & 74 & 36 & 9 & 3 & 321B9A67854\\
7 & 64 & 32 & 6 & 8 & 321B95A7864\\
8 & 52 & 24 & 3 & 1 & 321B975A864\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 3. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 84 & 72 & 0 & 0 & 0 & 0 & 0 & 14400\\
0 & $-$ & 84 & 0 & 0 & 0 & 0 & 0 & 0 & 10080\\
1 & + & 84 & 72 & 0 & 0 & 0 & 0 & 0 & 14400\\
1 & $-$ & 84 & 0 & 0 & 0 & 0 & 0 & 0 & 10080\\
2 & + & 69 & 84 & 0 & 0 & 0 & 0 & 0 & 13320\\
2 & $-$ & 69 & 0 & 0 & 0 & 0 & 0 & 0 & 8280\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 14400, realized by the word $12AB6789453$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 3264 & 1632 & 1632 & 1,1\\
3 & 26244 & 17496 & 17496 & 1,1\\
4 & 113664 & 85248 & 85248 & 1,1\\
5 & 352500 & 282000 & 282000 & 1,1\\
8 & 3784704 & 3311616 & 3311616 & 1,1\\
10 & 11640000 & 10476000 & 10476000 & 1,1\\
20 & 378240000 & 359328000 & 359328000 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12AB6789453$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1632,15864,51888,77112,53856,14400).
\]
\end{prop}

There are 10 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 3 & 0 & 0 & 0 & 0 & 0\\
1,9 & 6 & 264 & 780 & 960 & 516 & 96\\
11,11 & 1 & 160 & 596 & 952 & 696 & 192\\
9,9 & 3 & 256 & 824 & 1168 & 768 & 192\\
1,3 & 12 & 276 & 903 & 1262 & 804 & 192\\
9,11 & 2 & 304 & 992 & 1360 & 840 & 192\\
3,9 & 18 & 312 & 1092 & 1632 & 1116 & 288\\
3,3 & 3 & 192 & 888 & 1616 & 1296 & 384\\
5,5 & 10 & 288 & 1116 & 1832 & 1368 & 384\\
3,5 & 8 & 360 & 1314 & 2036 & 1440 & 384\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 15432}\label{t15432}\markright{\normalfont\small\color{ink}Pattern 15432\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $15432$ at length eleven,
\[
       (M_0,M_1,M_2)=(252,126,45).
\]
Exactly 6 permutations attain $M_2$. Among these the greatest initial count is 210. It is attained by $123BA987654$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 42 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 45.

The symmetry class is
\[
 15432,\quad 23451,\quad 43215,\quad 51234 .
\]

The maximal consecutive monotone runs with consecutive ranks are $1$, $5432$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $5432$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 1 & 4321\\
2 & 5 & 1432\\
3 & 4 & 1432\\
4 & 3 & 1432\\
5 & 2 & 1432\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,4,5,6,7 of the permutation $123BA987654$ have values 1,B,A,9,8. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=123BA987654$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,26){\color{accent}\circle*{8}}\put(47,39){\color{black!50}\circle*{4}}\put(67,52){\color{black!50}\circle*{4}}\put(87,156){\color{accent}\circle*{8}}\put(107,143){\color{accent}\circle*{8}}\put(127,130){\color{accent}\circle*{8}}\put(147,117){\color{accent}\circle*{8}}\put(167,104){\color{black!50}\circle*{4}}\put(187,91){\color{black!50}\circle*{4}}\put(207,78){\color{black!50}\circle*{4}}\put(227,65){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 1 & 2 & 3 & B & A & 9 & 8 & 7 & 6 & 5 & 4\\
$a_i$ & 70 & 70 & 70 & 105 & 105 & 105 & 105 & 105 & 105 & 105 & 105\\
Left & 140 & 140 & 140 & 105 & 105 & 105 & 105 & 105 & 105 & 105 & 105\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 1260. The worst single deletion leaves 105 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 70 & 70 & 70 & 70 & 70 & 70 & 70 & 70 & 70 & 70\\
2 &  & 70 & 70 & 70 & 70 & 70 & 70 & 70 & 70 & 70\\
3 &  &  & 70 & 70 & 70 & 70 & 70 & 70 & 70 & 70\\
4 &  &  &  & 45 & 45 & 45 & 45 & 45 & 45 & 45\\
5 &  &  &  &  & 45 & 45 & 45 & 45 & 45 & 45\\
6 &  &  &  &  &  & 45 & 45 & 45 & 45 & 45\\
7 &  &  &  &  &  &  & 45 & 45 & 45 & 45\\
8 &  &  &  &  &  &  &  & 45 & 45 & 45\\
9 &  &  &  &  &  &  &  &  & 45 & 45\\
10 &  &  &  &  &  &  &  &  &  & 45\\\bottomrule\end{tabular}\end{center}
The least entry is 45, attained by 28 pairs. For example deleting positions 4 and 5 kills 105 and 105 copies respectively, with 45 counted in both lists. Thus
\[
                210-105-105+45=45 .
\]
The pair array has sum 3150. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 210/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(45,28)$\quad $(70,27)$\end{center}
The variance is $18900/121$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 252/11\rfloor=137$ and $\lfloor15\cdot 252/55\rfloor=68$ once the ordinary maximum has been computed. The respective differences from the true optima are 11 and 23. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 5 & 1 & 0 & 720 & 0 & 720\\
7 & 15 & 1 & 2 & 2 & 0 & 5040\\
8 & 35 & 1 & 10 & 2 & 0 & 40320\\
9 & 70 & 3 & 30 & 2 & 3 & 6\\
10 & 140 & 2 & 70 & 2 & 15 & 6\\
11 & 252 & 2 & 126 & 2 & 45 & 6\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 15432 & 15432 & 15432\\
6 & 165432 & 165432 & 165432\\
7 & 1765432 & 1276543 & 1765432\\
8 & 18765432 & 12876543 & 18765432\\
9 & 129876543 & 129876543 & 123987654\\
10 & 12A9876543 & 12A9876543 & 123A987654\\
11 & 12BA9876543 & 12BA9876543 & 123BA987654\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
252 & 0 & 2 & 12BA9876543\\
210 & 45 & 6 & 123BA987654\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 210 the guarantee is 45. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
148 & 10 & 72 & 10 & 0 & 10 & 12A987B6543\\
149 & 10 & 73 & 10 & 1 & 10 & 127BA986543\\
150 & 42 & 70 & 42 & 0 & 42 & 129AB876543\\
155 & 42 & 75 & 14 & 15 & 14 & 125BA987643\\
160 & 56 & 78 & 24 & 0 & 56 & 128BA976543\\
161 & 21 & 35 & 5 & 0 & 21 & 14BA9876532\\
165 & 42 & 75 & 42 & 27 & 42 & 123AB987654\\
170 & 42 & 82 & 42 & 0 & 42 & 12AB8976543\\
175 & 16 & 85 & 12 & 35 & 12 & 124BA987653\\
180 & 28 & 90 & 28 & 0 & 28 & 129BA876543\\
182 & 9 & 0 & 9 & 0 & 9 & 1AB98765432\\
196 & 4 & 70 & 4 & 0 & 4 & 13BA9876542\\
210 & 23 & 105 & 22 & 45 & 6 & 123BA987654\\
252 & 2 & 126 & 2 & 0 & 2 & 12BA9876543\\\bottomrule\end{tabular}\end{center}
There are 155 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 140 & 70 & 15 & 6 & B123A987654\\
2 & 210 & 70 & 25 & 6 & 1B23A987654\\
3 & 252 & 126 & 35 & 6 & 12B3A987654\\
4 & 210 & 105 & 45 & 6 & 123BA987654\\
5 & 180 & 90 & 27 & 6 & 123AB987654\\
6 & 160 & 78 & 18 & 6 & 123A9B87654\\
7 & 148 & 72 & 15 & 6 & 123A98B7654\\
8 & 142 & 70 & 15 & 6 & 123A987B654\\
9 & 140 & 70 & 15 & 6 & 123A9876B54\\
10 & 140 & 70 & 15 & 6 & 123A98765B4\\
11 & 140 & 70 & 15 & 6 & 123A987654B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 4. The loss from requiring the least favorable position is 30. To see the role of the target maximum, note that its position in $15432$ is 2. If an occurrence uses the host maximum, it must therefore use 1 earlier and 3 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{1}\binom{11-i}{3}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 0 & 0 & 0 & 152637 & 12345678BA9\\
3 & 48 & 24 & 0 & 2203488 & 1234567BA98\\
4 & 96 & 32 & 2 & 12 & 126B5A49387\\
5 & 132 & 56 & 12 & 15 & 123AB897654\\
6 & 170 & 82 & 27 & 7 & 123AB987654\\
7 & 210 & 105 & 45 & 1 & 123BA987654\\
8 & 252 & 126 & 45 & 4 & 132BA987654\\
9 & 252 & 126 & 45 & 1 & 321BA987654\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 7. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 3 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $3\le d\le 9$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 252 & 0 & 0 & 0 & 0 & 0 & 0 & 30240\\
0 & $-$ & 252 & 504 & 72 & 144 & 0 & 19 & 0 & 65615\\
1 & + & 252 & 0 & 0 & 0 & 0 & 0 & 0 & 30240\\
1 & $-$ & 252 & 504 & 72 & 144 & 0 & 19 & 0 & 65615\\
2 & + & 210 & 0 & 0 & 0 & 0 & 0 & 0 & 25200\\
2 & $-$ & 210 & 504 & 84 & 168 & 0 & 27 & 0 & 61455\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 65615, realized by the word $12BA9876543$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 12240 & 6120 & 6120 & 2,2\\
3 & 105300 & 70200 & 70200 & 2,2\\
4 & 471244 & 353430 & 353430 & 2,2\\
5 & 1489975 & 1191960 & 1191964 & 2,2\\
8 & 16461200 & 14403180 & 14403305 & 2,2\\
10 & 51105900 & 45994120 & 45994554 & 2,2\\
20 & 1691969100 & 1607339790 & 1607352234 & 2,2\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $12BA9876543$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 2. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (6120,64080,219150,336150,240576,65615).
\]
\end{prop}

There are 6 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
2,2 & 1 & 0 & 0 & 0 & 0 & 0\\
1,2 & 1 & 0 & 0 & 0 & 4 & 3\\
1,1 & 1 & 0 & 0 & 2 & 9 & 6\\
2,3 & 9 & 1020 & 3530 & 5010 & 3164 & 733\\
1,3 & 9 & 1020 & 3530 & 5013 & 3170 & 736\\
3,3 & 45 & 1160 & 4540 & 7342 & 5359 & 1466\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 21354}\label{t21354}\markright{\normalfont\small\color{ink}Pattern 21354\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $21354$ at length eleven,
\[
       (M_0,M_1,M_2)=(120,60,19).
\]
Exactly 2 permutations attain $M_2$. Among these the greatest initial count is 114. It is attained by $4321576BA98$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 6 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 19.

The symmetry class is
\[
 21354,\quad 45312 .
\]

The maximal consecutive monotone runs with consecutive ranks are $21$, $3$, $54$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $21$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 1243\\
2 & 1 & 1243\\
3 & 3 & 2143\\
4 & 5 & 2134\\
5 & 4 & 2134\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,5,6,7 of the permutation $4321576BA98$ have values 4,3,5,7,6. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=4321576BA98$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,65){\color{accent}\circle*{8}}\put(47,52){\color{accent}\circle*{8}}\put(67,39){\color{black!50}\circle*{4}}\put(87,26){\color{black!50}\circle*{4}}\put(107,78){\color{accent}\circle*{8}}\put(127,104){\color{accent}\circle*{8}}\put(147,91){\color{accent}\circle*{8}}\put(167,156){\color{black!50}\circle*{4}}\put(187,143){\color{black!50}\circle*{4}}\put(207,130){\color{black!50}\circle*{4}}\put(227,117){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 4 & 3 & 2 & 1 & 5 & 7 & 6 & B & A & 9 & 8\\
$a_i$ & 57 & 57 & 57 & 57 & 42 & 42 & 42 & 54 & 54 & 54 & 54\\
Left & 57 & 57 & 57 & 57 & 72 & 72 & 72 & 60 & 60 & 60 & 60\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 684. The worst single deletion leaves 57 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 19 & 19 & 19 & 36 & 36 & 36 & 30 & 30 & 30 & 30\\
2 &  & 19 & 19 & 36 & 36 & 36 & 30 & 30 & 30 & 30\\
3 &  &  & 19 & 36 & 36 & 36 & 30 & 30 & 30 & 30\\
4 &  &  &  & 36 & 36 & 36 & 30 & 30 & 30 & 30\\
5 &  &  &  &  & 36 & 36 & 36 & 36 & 36 & 36\\
6 &  &  &  &  &  & 36 & 36 & 36 & 36 & 36\\
7 &  &  &  &  &  &  & 36 & 36 & 36 & 36\\
8 &  &  &  &  &  &  &  & 24 & 24 & 24\\
9 &  &  &  &  &  &  &  &  & 24 & 24\\
10 &  &  &  &  &  &  &  &  &  & 24\\\bottomrule\end{tabular}\end{center}
The least entry is 19, attained by 6 pairs. For example deleting positions 1 and 2 kills 57 and 57 copies respectively, with 19 counted in both lists. Thus
\[
                114-57-57+19=19 .
\]
The pair array has sum 1710. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 114/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(19,6)$\quad $(24,6)$\quad $(30,16)$\quad $(36,27)$\end{center}
The variance is $20334/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 120/11\rfloor=65$ and $\lfloor15\cdot 120/55\rfloor=32$ once the ordinary maximum has been computed. The respective differences from the true optima are 5 and 13. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 2 & 0 & 720 & 0 & 720\\
7 & 9 & 1 & 0 & 5040 & 0 & 5040\\
8 & 18 & 4 & 6 & 2 & 0 & 40320\\
9 & 36 & 5 & 12 & 4 & 0 & 362880\\
10 & 72 & 2 & 36 & 2 & 6 & 7\\
11 & 120 & 4 & 60 & 4 & 19 & 2\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 21354 & 21354 & 21354\\
6 & 213654 & 213654 & 213654\\
7 & 3214765 & 3214765 & 3214765\\
8 & 32145876 & 32145876 & 32145876\\
9 & 321459876 & 321459876 & 321459876\\
10 & 432156A987 & 432156A987 & 321546A987\\
11 & 432156BA987 & 432156BA987 & 4321576BA98\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
120 & 0 & 4 & 432156BA987\\
114 & 19 & 2 & 4321576BA98\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 114 the guarantee is 19. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
87 & 20 & 42 & 8 & 16 & 8 & 432517B6A98\\
88 & 16 & 38 & 4 & 12 & 4 & 3251476BA98\\
90 & 208 & 45 & 4 & 15 & 2 & 3216547BA98\\
91 & 20 & 46 & 4 & 17 & 4 & 4325168BA97\\
93 & 6 & 43 & 4 & 12 & 4 & 3521476BA98\\
95 & 6 & 38 & 6 & 0 & 6 & 3421576BA98\\
96 & 46 & 48 & 28 & 16 & 4 & 4321685BA97\\
100 & 19 & 40 & 14 & 10 & 2 & 321546BA987\\
102 & 18 & 51 & 14 & 17 & 8 & 4321568BA97\\
103 & 6 & 52 & 6 & 6 & 6 & 4321659BA87\\
105 & 4 & 54 & 4 & 18 & 4 & 4321658BA97\\
108 & 20 & 54 & 20 & 18 & 4 & 4321567BA98\\
114 & 2 & 57 & 2 & 19 & 2 & 4321576BA98\\
120 & 4 & 60 & 4 & 0 & 4 & 432156BA987\\\bottomrule\end{tabular}\end{center}
There are 101 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 72 & 36 & 6 & 7 & B321546A987\\
2 & 72 & 36 & 6 & 7 & 3B21546A987\\
3 & 72 & 36 & 6 & 7 & 32B1546A987\\
4 & 72 & 36 & 6 & 9 & 215B4376A98\\
5 & 78 & 36 & 12 & 1 & 4325B176A98\\
6 & 102 & 36 & 12 & 7 & 43215B67A98\\
7 & 120 & 60 & 18 & 1 & 432165B7A98\\
8 & 120 & 60 & 19 & 2 & 4321576BA98\\
9 & 100 & 48 & 15 & 1 & 43215876BA9\\
10 & 84 & 36 & 12 & 3 & 432156A87B9\\
11 & 72 & 36 & 6 & 7 & 321546A987B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 8. The loss from requiring the least favorable position is 13. To see the role of the target maximum, note that its position in $21354$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 4 & 2471369B58A\\
3 & 64 & 32 & 4 & 4 & 2461358B7A9\\
4 & 80 & 36 & 9 & 4 & 3251468B7A9\\
5 & 96 & 48 & 12 & 14 & 2514367BA98\\
6 & 108 & 54 & 18 & 1 & 4321567BA98\\
7 & 120 & 60 & 19 & 2 & 4321576BA98\\
8 & 120 & 60 & 18 & 1 & 4321765BA98\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 7. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
0 & $-$ & 120 & 156 & 49 & 0 & 0 & 0 & 0 & 25230\\
1 & + & 120 & 0 & 0 & 0 & 0 & 0 & 0 & 14400\\
1 & $-$ & 120 & 156 & 49 & 0 & 0 & 0 & 0 & 25230\\
2 & + & 114 & 0 & 0 & 0 & 0 & 0 & 0 & 13680\\
2 & $-$ & 114 & 172 & 64 & 0 & 0 & 0 & 0 & 25920\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 25920, realized by the word $4321576BA98$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 5152 & 2812 & 2812 & 1,1\\
3 & 43362 & 29943 & 29943 & 1,1\\
4 & 192000 & 146992 & 146992 & 1,1\\
5 & 603250 & 489475 & 489475 & 1,1\\
8 & 6602752 & 5818048 & 5818048 & 1,1\\
10 & 20436000 & 18487900 & 18487900 & 1,1\\
20 & 672448000 & 640231600 & 640231600 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $4321576BA98$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2812,27131,89918,135516,95856,25920).
\]
\end{prop}

There are 10 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 10 & 0 & 0 & 0 & 0 & 0\\
1,8 & 16 & 170 & 577 & 784 & 462 & 96\\
8,8 & 10 & 104 & 463 & 826 & 654 & 192\\
1,5 & 4 & 254 & 889 & 1276 & 816 & 192\\
5,8 & 4 & 296 & 1111 & 1690 & 1146 & 288\\
5,5 & 1 & 324 & 1215 & 1934 & 1404 & 384\\
1,6 & 8 & 338 & 1399 & 2332 & 1734 & 480\\
6,8 & 8 & 359 & 1543 & 2653 & 2028 & 576\\
5,6 & 2 & 408 & 1791 & 3098 & 2370 & 672\\
6,6 & 3 & 436 & 2093 & 3906 & 3192 & 960\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 21453}\label{t21453}\markright{\normalfont\small\color{ink}Pattern 21453\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $21453$ at length eleven,
\[
       (M_0,M_1,M_2)=(120,60,19).
\]
The unique optimizer of $M_2$ has initial count 114. It is attained by $432189AB675$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 6 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 19.

The symmetry class is
\[
 21453,\quad 21534,\quad 23154,\quad 31254,\quad 35412,\quad 43512,\quad 45132,\quad 45213 .
\]

The maximal consecutive monotone runs with consecutive ranks are $21$, $45$, $3$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $21$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 1342\\
2 & 1 & 1342\\
3 & 4 & 2143\\
4 & 5 & 2143\\
5 & 3 & 2134\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,5,6,9 of the permutation $432189AB675$ have values 4,3,8,9,6. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=432189AB675$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,65){\color{accent}\circle*{8}}\put(47,52){\color{accent}\circle*{8}}\put(67,39){\color{black!50}\circle*{4}}\put(87,26){\color{black!50}\circle*{4}}\put(107,117){\color{accent}\circle*{8}}\put(127,130){\color{accent}\circle*{8}}\put(147,143){\color{black!50}\circle*{4}}\put(167,156){\color{black!50}\circle*{4}}\put(187,91){\color{accent}\circle*{8}}\put(207,104){\color{black!50}\circle*{4}}\put(227,78){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 4 & 3 & 2 & 1 & 8 & 9 & A & B & 6 & 7 & 5\\
$a_i$ & 57 & 57 & 57 & 57 & 54 & 54 & 54 & 54 & 42 & 42 & 42\\
Left & 57 & 57 & 57 & 57 & 60 & 60 & 60 & 60 & 72 & 72 & 72\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 684. The worst single deletion leaves 57 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 19 & 19 & 19 & 30 & 30 & 30 & 30 & 36 & 36 & 36\\
2 &  & 19 & 19 & 30 & 30 & 30 & 30 & 36 & 36 & 36\\
3 &  &  & 19 & 30 & 30 & 30 & 30 & 36 & 36 & 36\\
4 &  &  &  & 30 & 30 & 30 & 30 & 36 & 36 & 36\\
5 &  &  &  &  & 24 & 24 & 24 & 36 & 36 & 36\\
6 &  &  &  &  &  & 24 & 24 & 36 & 36 & 36\\
7 &  &  &  &  &  &  & 24 & 36 & 36 & 36\\
8 &  &  &  &  &  &  &  & 36 & 36 & 36\\
9 &  &  &  &  &  &  &  &  & 36 & 36\\
10 &  &  &  &  &  &  &  &  &  & 36\\\bottomrule\end{tabular}\end{center}
The least entry is 19, attained by 6 pairs. For example deleting positions 1 and 2 kills 57 and 57 copies respectively, with 19 counted in both lists. Thus
\[
                114-57-57+19=19 .
\]
The pair array has sum 1710. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 114/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(19,6)$\quad $(24,6)$\quad $(30,16)$\quad $(36,27)$\end{center}
The variance is $20334/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 120/11\rfloor=65$ and $\lfloor15\cdot 120/55\rfloor=32$ once the ordinary maximum has been computed. The respective differences from the true optima are 5 and 13. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 2 & 0 & 720 & 0 & 720\\
7 & 9 & 1 & 0 & 5040 & 0 & 5040\\
8 & 18 & 4 & 6 & 2 & 0 & 40320\\
9 & 36 & 5 & 12 & 4 & 0 & 362880\\
10 & 72 & 2 & 36 & 2 & 6 & 3\\
11 & 120 & 4 & 60 & 4 & 19 & 1\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 21453 & 21453 & 21453\\
6 & 214563 & 214563 & 214563\\
7 & 3215674 & 3215674 & 3215674\\
8 & 32167845 & 32167845 & 32156784\\
9 & 321678945 & 321678945 & 321678945\\
10 & 4321789A56 & 4321789A56 & 432189A675\\
11 & 4321789AB56 & 4321789AB56 & 432189AB675\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
120 & 0 & 4 & 4321789AB56\\
114 & 19 & 1 & 432189AB675\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 114 the guarantee is 19. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
85 & 44 & 37 & 1 & 7 & 1 & 432187AB695\\
87 & 3 & 39 & 1 & 10 & 1 & 432819AB675\\
88 & 1 & 40 & 1 & 0 & 1 & 4362189AB57\\
89 & 1 & 40 & 1 & 0 & 1 & 4362189AB75\\
90 & 178 & 45 & 2 & 15 & 1 & 43219AB6785\\
91 & 2 & 46 & 2 & 7 & 2 & 432187AB956\\
93 & 3 & 43 & 1 & 12 & 1 & 532189AB674\\
95 & 3 & 38 & 3 & 0 & 3 & 342189AB675\\
96 & 47 & 48 & 32 & 16 & 2 & 432179AB586\\
100 & 16 & 40 & 13 & 10 & 1 & 543219AB786\\
102 & 14 & 51 & 12 & 17 & 6 & 432179AB685\\
108 & 21 & 54 & 21 & 18 & 5 & 432189AB567\\
114 & 1 & 57 & 1 & 19 & 1 & 432189AB675\\
120 & 4 & 60 & 4 & 0 & 4 & 4321789AB56\\\bottomrule\end{tabular}\end{center}
There are 97 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 72 & 36 & 6 & 3 & B432179A685\\
2 & 72 & 36 & 6 & 3 & 4B32179A685\\
3 & 72 & 36 & 6 & 3 & 43B2179A685\\
4 & 72 & 36 & 6 & 3 & 432B179A685\\
5 & 72 & 36 & 6 & 7 & 4321B79A685\\
6 & 84 & 36 & 12 & 2 & 43219B78A56\\
7 & 96 & 48 & 15 & 1 & 43219AB6785\\
8 & 114 & 57 & 19 & 1 & 432189AB675\\
9 & 120 & 60 & 17 & 3 & 432189A6B75\\
10 & 102 & 36 & 12 & 4 & 432189A57B6\\
11 & 72 & 36 & 6 & 3 & 432179A685B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 8. The loss from requiring the least favorable position is 13. To see the role of the target maximum, note that its position in $21453$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 80 & 40 & 1 & 1 & 258147AB369\\
3 & 100 & 48 & 4 & 2 & 326158AB479\\
4 & 120 & 60 & 18 & 1 & 432189AB567\\
5 & 120 & 60 & 19 & 1 & 432189AB675\\
6 & 120 & 60 & 18 & 1 & 432189AB765\\
7 & 100 & 48 & 12 & 7 & 43218A6B975\\
8 & 80 & 40 & 6 & 1 & 4321A86B975\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 5. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 120 & 60 & 0 & 0 & 0 & 0 & 0 & 18000\\
0 & $-$ & 120 & 80 & 0 & 0 & 0 & 0 & 0 & 19200\\
1 & + & 120 & 60 & 0 & 0 & 0 & 0 & 0 & 18000\\
1 & $-$ & 120 & 80 & 0 & 0 & 0 & 0 & 0 & 19200\\
2 & + & 114 & 84 & 0 & 0 & 0 & 0 & 0 & 18720\\
2 & $-$ & 114 & 76 & 0 & 0 & 0 & 0 & 0 & 18240\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 19200, realized by the word $4321789AB56$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 4480 & 2240 & 2240 & 10,10\\
3 & 35640 & 23760 & 23760 & 10,10\\
4 & 153600 & 115200 & 115200 & 10,10\\
5 & 475000 & 380000 & 380000 & 10,10\\
8 & 5079040 & 4444160 & 4444160 & 10,10\\
10 & 15600000 & 14040000 & 14040000 & 10,10\\
20 & 505600000 & 480320000 & 480320000 & 10,10\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $4321789AB56$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 10. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (2240,21520,69920,103440,72000,19200).
\]
\end{prop}

There are 6 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
10,10 & 3 & 0 & 0 & 0 & 0 & 0\\
1,1 & 10 & 160 & 380 & 360 & 120 & 0\\
1,10 & 8 & 280 & 710 & 700 & 240 & 0\\
1,5 & 30 & 448 & 1532 & 2248 & 1512 & 384\\
5,5 & 5 & 448 & 1928 & 3376 & 2640 & 768\\
5,6 & 10 & 560 & 2212 & 3656 & 2736 & 768\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 21543}\label{t21543}\markright{\normalfont\small\color{ink}Pattern 21543\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $21543$ at length eleven,
\[
       (M_0,M_1,M_2)=(210,105,40).
\]
The unique optimizer of $M_2$ has initial count 200. It is attained by $54321BA9876$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 10 initial occurrences. Even the best ordinary maximizer keeps only 35 against a worst pair, a shortfall of 5.

The symmetry class is
\[
 21543,\quad 32154,\quad 34512,\quad 45123 .
\]

The maximal consecutive monotone runs with consecutive ranks are $21$, $543$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $21$ can be read inside a single decreasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 1432\\
2 & 1 & 1432\\
3 & 5 & 2143\\
4 & 4 & 2143\\
5 & 3 & 2143\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,6,7,8 of the permutation $54321BA9876$ have values 5,4,B,A,9. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=54321BA9876$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,78){\color{accent}\circle*{8}}\put(47,65){\color{accent}\circle*{8}}\put(67,52){\color{black!50}\circle*{4}}\put(87,39){\color{black!50}\circle*{4}}\put(107,26){\color{black!50}\circle*{4}}\put(127,156){\color{accent}\circle*{8}}\put(147,143){\color{accent}\circle*{8}}\put(167,130){\color{accent}\circle*{8}}\put(187,117){\color{black!50}\circle*{4}}\put(207,104){\color{black!50}\circle*{4}}\put(227,91){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 5 & 4 & 3 & 2 & 1 & B & A & 9 & 8 & 7 & 6\\
$a_i$ & 80 & 80 & 80 & 80 & 80 & 100 & 100 & 100 & 100 & 100 & 100\\
Left & 120 & 120 & 120 & 120 & 120 & 100 & 100 & 100 & 100 & 100 & 100\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 1200. The worst single deletion leaves 100 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
2 &  & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
3 &  &  & 60 & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
4 &  &  &  & 60 & 60 & 60 & 60 & 60 & 60 & 60\\
5 &  &  &  &  & 60 & 60 & 60 & 60 & 60 & 60\\
6 &  &  &  &  &  & 40 & 40 & 40 & 40 & 40\\
7 &  &  &  &  &  &  & 40 & 40 & 40 & 40\\
8 &  &  &  &  &  &  &  & 40 & 40 & 40\\
9 &  &  &  &  &  &  &  &  & 40 & 40\\
10 &  &  &  &  &  &  &  &  &  & 40\\\bottomrule\end{tabular}\end{center}
The least entry is 40, attained by 15 pairs. For example deleting positions 6 and 7 kills 100 and 100 copies respectively, with 40 counted in both lists. Thus
\[
                200-100-100+40=40 .
\]
The pair array has sum 3000. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 200/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(40,15)$\quad $(60,40)$\end{center}
The variance is $9600/121$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 210/11\rfloor=114$ and $\lfloor15\cdot 210/55\rfloor=57$ once the ordinary maximum has been computed. The respective differences from the true optima are 9 and 17. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 4 & 1 & 0 & 720 & 0 & 720\\
7 & 12 & 1 & 3 & 1 & 0 & 5040\\
8 & 30 & 1 & 10 & 1 & 0 & 40320\\
9 & 60 & 2 & 24 & 1 & 6 & 1\\
10 & 120 & 1 & 60 & 1 & 20 & 1\\
11 & 210 & 1 & 105 & 1 & 40 & 1\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 21543 & 21543 & 21543\\
6 & 216543 & 216543 & 216543\\
7 & 3217654 & 3217654 & 3217654\\
8 & 32187654 & 32187654 & 32187654\\
9 & 432198765 & 432198765 & 432198765\\
10 & 4321A98765 & 4321A98765 & 4321A98765\\
11 & 4321BA98765 & 4321BA98765 & 54321BA9876\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
210 & 35 & 1 & 4321BA98765\\
200 & 40 & 1 & 54321BA9876\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 200 the guarantee is 40. Raising the floor by one reduces the guarantee immediately to 35.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
136 & 4 & 64 & 2 & 24 & 2 & 5432BA19876\\
138 & 20 & 66 & 10 & 23 & 8 & 43218BA9765\\
140 & 33 & 70 & 5 & 20 & 20 & 25431BA9876\\
144 & 20 & 63 & 20 & 18 & 20 & 45321AB9876\\
145 & 2 & 55 & 2 & 0 & 2 & 3521BA98764\\
150 & 40 & 72 & 12 & 27 & 2 & 46321BA9875\\
156 & 10 & 78 & 10 & 26 & 10 & 43219BA8765\\
160 & 16 & 80 & 9 & 32 & 3 & 45231BA9876\\
165 & 2 & 75 & 2 & 20 & 2 & 432B1A98765\\
168 & 1 & 56 & 1 & 0 & 1 & 321BA987654\\
175 & 3 & 70 & 3 & 0 & 3 & 3421BA98765\\
180 & 10 & 90 & 10 & 36 & 4 & 45321BA9876\\
200 & 1 & 100 & 1 & 40 & 1 & 54321BA9876\\
210 & 1 & 105 & 1 & 35 & 1 & 4321BA98765\\\bottomrule\end{tabular}\end{center}
There are 145 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 120 & 60 & 20 & 1 & B4321A98765\\
2 & 120 & 60 & 20 & 1 & 4B321A98765\\
3 & 135 & 60 & 20 & 1 & 43B21A98765\\
4 & 168 & 75 & 20 & 1 & 432B1A98765\\
5 & 210 & 105 & 35 & 1 & 4321BA98765\\
6 & 200 & 100 & 40 & 1 & 54321BA9876\\
7 & 160 & 78 & 26 & 1 & 4321A9B8765\\
8 & 138 & 66 & 23 & 1 & 4321A98B765\\
9 & 126 & 60 & 21 & 1 & 4321A987B65\\
10 & 120 & 60 & 20 & 1 & 4321A9876B5\\
11 & 120 & 60 & 20 & 1 & 4321A98765B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 6. The loss from requiring the least favorable position is 20. To see the role of the target maximum, note that its position in $21543$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 0 & 0 & 0 & 152637 & 12345678BA9\\
3 & 48 & 24 & 0 & 2203488 & 1234567BA98\\
4 & 80 & 32 & 2 & 3 & 27156B4A398\\
5 & 100 & 48 & 9 & 1 & 456123BA987\\
6 & 128 & 60 & 20 & 5 & 4321AB89675\\
7 & 160 & 80 & 32 & 3 & 45231BA9876\\
8 & 180 & 90 & 36 & 4 & 45321BA9876\\
9 & 210 & 105 & 40 & 1 & 54321BA9876\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 9. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 3 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $3\le d\le 9$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 210 & 0 & 0 & 0 & 0 & 0 & 0 & 25200\\
0 & $-$ & 210 & 392 & 168 & 42 & 28 & 0 & 0 & 54880\\
1 & + & 210 & 0 & 0 & 0 & 0 & 0 & 0 & 25200\\
1 & $-$ & 210 & 392 & 168 & 42 & 28 & 0 & 0 & 54880\\
2 & + & 200 & 0 & 0 & 0 & 0 & 0 & 0 & 24000\\
2 & $-$ & 200 & 400 & 150 & 60 & 30 & 0 & 0 & 54000\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 54880, realized by the word $4321BA98765$ with decreasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 10192 & 5460 & 5460 & 1,1\\
3 & 87780 & 59850 & 59850 & 1,1\\
4 & 393120 & 298116 & 298116 & 1,1\\
5 & 1243550 & 1001385 & 1001385 & 1,1\\
8 & 13749120 & 12058200 & 12058200 & 1,1\\
10 & 42697200 & 38482220 & 38482220 & 1,1\\
20 & 1414352800 & 1344082740 & 1344082740 & 1,1\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $4321BA98765$ with decreasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 1. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (5460,54390,183876,281127,201096,54880).
\]
\end{prop}

There are 3 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
1,1 & 10 & 0 & 0 & 0 & 0 & 0\\
1,5 & 28 & 546 & 2304 & 3855 & 2856 & 784\\
5,5 & 28 & 700 & 3404 & 6376 & 5215 & 1568\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 23514}\label{t23514}\markright{\normalfont\small\color{ink}Pattern 23514\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $23514$ at length eleven,
\[
       (M_0,M_1,M_2)=(80,40,6).
\]
Exactly 47 permutations attain $M_2$. Among these the greatest initial count is 61. It is attained by $4567B2A3918$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 19 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 6.

The symmetry class is
\[
 23514,\quad 25134,\quad 25413,\quad 31452,\quad 35214,\quad 41253,\quad 41532,\quad 43152 .
\]

The maximal consecutive monotone runs with consecutive ranks are $23$, $5$, $1$, $4$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $23$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 2413\\
2 & 3 & 2413\\
3 & 5 & 2314\\
4 & 1 & 1243\\
5 & 4 & 2341\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,5,6,7 of the permutation $4567B2A3918$ have values 4,5,B,2,A. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=4567B2A3918$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,65){\color{accent}\circle*{8}}\put(47,78){\color{accent}\circle*{8}}\put(67,91){\color{black!50}\circle*{4}}\put(87,104){\color{black!50}\circle*{4}}\put(107,156){\color{accent}\circle*{8}}\put(127,39){\color{accent}\circle*{8}}\put(147,143){\color{accent}\circle*{8}}\put(167,52){\color{black!50}\circle*{4}}\put(187,130){\color{black!50}\circle*{4}}\put(207,26){\color{black!50}\circle*{4}}\put(227,117){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 4 & 5 & 6 & 7 & B & 2 & A & 3 & 9 & 1 & 8\\
$a_i$ & 30 & 30 & 30 & 30 & 36 & 19 & 24 & 25 & 25 & 19 & 37\\
Left & 31 & 31 & 31 & 31 & 25 & 42 & 37 & 36 & 36 & 42 & 24\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 366. The worst single deletion leaves 24 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 11 & 11 & 11 & 13 & 21 & 19 & 18 & 18 & 21 & 12\\
2 &  & 11 & 11 & 13 & 21 & 19 & 18 & 18 & 21 & 12\\
3 &  &  & 11 & 13 & 21 & 19 & 18 & 18 & 21 & 12\\
4 &  &  &  & 13 & 21 & 19 & 18 & 18 & 21 & 12\\
5 &  &  &  &  & 24 & 7 & 12 & 12 & 12 & 6\\
6 &  &  &  &  &  & 24 & 18 & 24 & 24 & 12\\
7 &  &  &  &  &  &  & 24 & 18 & 24 & 12\\
8 &  &  &  &  &  &  &  & 24 & 18 & 12\\
9 &  &  &  &  &  &  &  &  & 24 & 6\\
10 &  &  &  &  &  &  &  &  &  & 24\\\bottomrule\end{tabular}\end{center}
The least entry is 6, attained by 2 pairs. For example deleting positions 5 and 11 kills 36 and 37 copies respectively, with 18 counted in both lists. Thus
\[
                61-36-37+18=6 .
\]
The pair array has sum 915. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 61/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(6,2)$\quad $(7,1)$\quad $(11,6)$\quad $(12,10)$\\$(13,4)$\quad $(18,11)$\quad $(19,4)$\quad $(21,8)$\\$(24,9)$\end{center}
The variance is $16068/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 80/11\rfloor=43$ and $\lfloor15\cdot 80/55\rfloor=21$ once the ordinary maximum has been computed. The respective differences from the true optima are 3 and 15. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 6 & 7 & 0 & 5040 & 0 & 5040\\
8 & 12 & 22 & 3 & 2 & 0 & 40320\\
9 & 24 & 26 & 8 & 8 & 0 & 362880\\
10 & 48 & 8 & 24 & 8 & 2 & 6\\
11 & 80 & 8 & 40 & 8 & 6 & 47\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 23514 & 23514 & 23514\\
6 & 234615 & 234615 & 234615\\
7 & 2345716 & 2345716 & 2345716\\
8 & 34581726 & 34581726 & 23457816\\
9 & 345891267 & 345891267 & 234589167\\
10 & 34569A1278 & 34569A1278 & 3467A19258\\
11 & 34567AB1289 & 34567AB1289 & 4567B2A3918\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
80 & 0 & 8 & 34567AB1289\\
63 & 2 & 2 & 34578B1A269\\
61 & 6 & 1 & 4567B2A3918\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 61 the guarantee is 6. Raising the floor by one reduces the guarantee immediately to 2.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
59 & 52 & 27 & 4 & 6 & 2 & 4568B23A179\\
60 & 654 & 28 & 56 & 6 & 17 & 4567B1A2938\\
61 & 24 & 28 & 8 & 6 & 1 & 4567B2A3918\\
62 & 21 & 24 & 10 & 0 & 21 & 34568AB1927\\
63 & 73 & 28 & 8 & 2 & 2 & 34578B1A269\\
64 & 124 & 32 & 72 & 0 & 124 & 24567AB1389\\
65 & 2 & 15 & 2 & 0 & 2 & 345679B1A28\\
66 & 108 & 30 & 68 & 0 & 108 & 345689B12A7\\
67 & 4 & 24 & 4 & 0 & 4 & 345689B127A\\
68 & 20 & 32 & 8 & 0 & 20 & 34569B1278A\\
70 & 20 & 34 & 4 & 0 & 20 & 345679B128A\\
72 & 112 & 36 & 112 & 0 & 112 & 34569AB1278\\
76 & 8 & 36 & 8 & 0 & 8 & 34568AB1279\\
80 & 8 & 40 & 8 & 0 & 8 & 34567AB1289\\\bottomrule\end{tabular}\end{center}
There are 73 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 48 & 24 & 2 & 6 & B3467A19258\\
2 & 48 & 24 & 2 & 6 & 3B467A19258\\
3 & 52 & 24 & 4 & 3 & 45B6A237918\\
4 & 60 & 28 & 6 & 4 & 456B27A1938\\
5 & 72 & 36 & 6 & 43 & 4567B1A2938\\
6 & 80 & 40 & 5 & 2 & 34678B1A259\\
7 & 80 & 40 & 4 & 12 & 346791B258A\\
8 & 60 & 24 & 3 & 21 & 2467A38B159\\
9 & 50 & 24 & 3 & 14 & 3467A192B58\\
10 & 48 & 24 & 2 & 6 & 3467A1925B8\\
11 & 48 & 24 & 2 & 6 & 3467A19258B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 4, 5. The loss from requiring the least favorable position is 4. To see the role of the target maximum, note that its position in $23514$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 80 & 40 & 4 & 3 & 34679B1258A\\
2 & 80 & 40 & 6 & 10 & 4568B127A39\\
3 & 80 & 40 & 6 & 31 & 4567B1A2938\\
4 & 80 & 40 & 6 & 6 & 4568B1A3297\\
5 & 72 & 36 & 3 & 5 & 4579B321A86\\
6 & 64 & 32 & 1 & 14 & 52693B841A7\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 2. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 80 & 40 & 0 & 0 & 0 & 0 & 0 & 12000\\
0 & $-$ & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
1 & + & 80 & 40 & 0 & 0 & 0 & 0 & 0 & 12000\\
1 & $-$ & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
2 & + & 61 & 43 & 0 & 0 & 0 & 0 & 0 & 9900\\
2 & $-$ & 61 & 0 & 0 & 0 & 0 & 0 & 0 & 7320\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 12000, realized by the word $34567AB1289$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 2880 & 1440 & 1440 & 6,6\\
3 & 22680 & 15120 & 15120 & 6,6\\
4 & 97280 & 72960 & 72960 & 6,6\\
5 & 300000 & 240000 & 240000 & 6,6\\
8 & 3194880 & 2795520 & 2795520 & 6,6\\
10 & 9800000 & 8820000 & 8820000 & 6,6\\
20 & 316800000 & 300960000 & 300960000 & 6,6\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $34567AB1289$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 6. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1440,13680,44160,65040,45120,12000).
\]
\end{prop}

There are 4 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
6,6 & 9 & 0 & 0 & 0 & 0 & 0\\
6,8 & 12 & 180 & 450 & 440 & 150 & 0\\
1,6 & 30 & 288 & 972 & 1416 & 948 & 240\\
1,1 & 15 & 352 & 1376 & 2272 & 1704 & 480\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 24153}\label{t24153}\markright{\normalfont\small\color{ink}Pattern 24153\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $24153$ at length eleven,
\[
       (M_0,M_1,M_2)=(53,24,5).
\]
Exactly 21 permutations attain $M_2$. Among these the greatest initial count is 49. It is attained by $46382A1B975$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 4 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 5.

The symmetry class is
\[
 24153,\quad 31524,\quad 35142,\quad 42513 .
\]

The maximal consecutive monotone runs with consecutive ranks are $2$, $4$, $1$, $5$, $3$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

No two consecutive positions have consecutive ranks. In every monotone inflation each occurrence therefore chooses five different blocks. Both orientations of the blocks give identical counts.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 3142\\
2 & 4 & 2143\\
3 & 1 & 1342\\
4 & 5 & 2413\\
5 & 3 & 2314\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,3,4,11 of the permutation $46382A1B975$ have values 4,6,3,8,5. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=46382A1B975$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,65){\color{accent}\circle*{8}}\put(47,91){\color{accent}\circle*{8}}\put(67,52){\color{accent}\circle*{8}}\put(87,117){\color{accent}\circle*{8}}\put(107,39){\color{black!50}\circle*{4}}\put(127,143){\color{black!50}\circle*{4}}\put(147,26){\color{black!50}\circle*{4}}\put(167,156){\color{black!50}\circle*{4}}\put(187,130){\color{black!50}\circle*{4}}\put(207,104){\color{black!50}\circle*{4}}\put(227,78){\color{accent}\circle*{8}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 4 & 6 & 3 & 8 & 2 & A & 1 & B & 9 & 7 & 5\\
$a_i$ & 25 & 19 & 18 & 27 & 22 & 19 & 25 & 25 & 18 & 22 & 25\\
Left & 24 & 30 & 31 & 22 & 27 & 30 & 24 & 24 & 31 & 27 & 24\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 294. The worst single deletion leaves 22 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 17 & 11 & 8 & 12 & 12 & 9 & 9 & 14 & 11 & 17\\
2 &  & 17 & 9 & 15 & 16 & 12 & 12 & 18 & 17 & 17\\
3 &  &  & 15 & 15 & 18 & 13 & 14 & 19 & 16 & 17\\
4 &  &  &  & 15 & 9 & 8 & 8 & 15 & 15 & 8\\
5 &  &  &  &  & 17 & 5 & 11 & 16 & 16 & 13\\
6 &  &  &  &  &  & 17 & 17 & 17 & 15 & 12\\
7 &  &  &  &  &  &  & 17 & 17 & 13 & 9\\
8 &  &  &  &  &  &  &  & 11 & 12 & 9\\
9 &  &  &  &  &  &  &  &  & 15 & 13\\
10 &  &  &  &  &  &  &  &  &  & 5\\\bottomrule\end{tabular}\end{center}
The least entry is 5, attained by 2 pairs. For example deleting positions 5 and 7 kills 22 and 25 copies respectively, with 3 counted in both lists. Thus
\[
                49-22-25+3=5 .
\]
The pair array has sum 735. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 49/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(5,2)$\quad $(8,4)$\quad $(9,6)$\quad $(11,4)$\\$(12,6)$\quad $(13,4)$\quad $(14,2)$\quad $(15,8)$\\$(16,4)$\quad $(17,12)$\quad $(18,2)$\quad $(19,1)$\end{center}
The variance is $7554/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 53/11\rfloor=28$ and $\lfloor15\cdot 53/55\rfloor=14$ once the ordinary maximum has been computed. The respective differences from the true optima are 4 and 9. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 2 & 10 & 0 & 720 & 0 & 720\\
7 & 5 & 2 & 0 & 5040 & 0 & 5040\\
8 & 10 & 5 & 3 & 1 & 0 & 40320\\
9 & 19 & 1 & 6 & 1 & 0 & 362880\\
10 & 32 & 52 & 16 & 32 & 2 & 1\\
11 & 53 & 4 & 24 & 640 & 5 & 21\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 24153 & 24153 & 24153\\
6 & 235164 & 235164 & 235164\\
7 & 2461753 & 2461753 & 2461753\\
8 & 35271864 & 35271864 & 35271864\\
9 & 357281964 & 357281964 & 357281964\\
10 & 3478129A56 & 3478129A56 & 3682951A74\\
11 & 3468291AB75 & 3468912AB75 & 46382A1B975\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
53 & 0 & 4 & 3468291AB75\\
49 & 5 & 5 & 46382A1B975\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 49 the guarantee is 5. Raising the floor by one reduces the guarantee immediately to 0.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
40 & 3646 & 20 & 8 & 5 & 2 & 3682A51B947\\
41 & 630 & 18 & 16 & 4 & 10 & 368A251B974\\
42 & 1646 & 20 & 16 & 4 & 14 & 36925A1B784\\
43 & 329 & 18 & 6 & 4 & 9 & 36952A1B784\\
44 & 1045 & 20 & 121 & 5 & 6 & 3682A51B974\\
45 & 250 & 20 & 4 & 4 & 4 & 46A3812B975\\
46 & 356 & 21 & 4 & 4 & 14 & 357912A4B86\\
47 & 62 & 21 & 4 & 5 & 8 & 46392A1B785\\
48 & 900 & 24 & 560 & 4 & 4 & 4738A12B956\\
49 & 27 & 22 & 1 & 5 & 5 & 46382A1B975\\
50 & 24 & 20 & 8 & 0 & 24 & 3468A12B975\\
51 & 28 & 24 & 16 & 0 & 28 & 34682A1B975\\
52 & 64 & 24 & 64 & 0 & 64 & 3468912AB75\\
53 & 4 & 23 & 4 & 0 & 4 & 3468291AB75\\\bottomrule\end{tabular}\end{center}
There are 54 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 32 & 16 & 2 & 1 & B3682951A74\\
2 & 32 & 16 & 2 & 1 & 3B682951A74\\
3 & 32 & 16 & 2 & 1 & 36B82951A74\\
4 & 32 & 16 & 3 & 1 & 4A3B6281975\\
5 & 36 & 16 & 2 & 45 & 25A4B718396\\
6 & 41 & 16 & 4 & 4 & 46923B81A75\\
7 & 52 & 24 & 4 & 8 & 4682A1B3957\\
8 & 53 & 24 & 5 & 19 & 3682A51B947\\
9 & 53 & 24 & 5 & 2 & 47391A62B85\\
10 & 43 & 18 & 4 & 3 & 357291A84B6\\
11 & 32 & 16 & 2 & 1 & 3682951A74B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 8, 9. The loss from requiring the least favorable position is 3. To see the role of the target maximum, note that its position in $24153$ is 4. If an occurrence uses the host maximum, it must therefore use 3 earlier and 1 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{3}\binom{11-i}{1}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 0 & 152637 & 12345678BA9\\
3 & 52 & 24 & 3 & 4 & 36925A17B48\\
4 & 53 & 24 & 5 & 1 & 46823A1B957\\
5 & 53 & 24 & 5 & 8 & 3682A51B947\\
6 & 53 & 24 & 5 & 11 & 3682A51B974\\
7 & 52 & 24 & 5 & 1 & 463A821B975\\
8 & 48 & 24 & 1 & 1 & 852A741B963\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 4. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 53 & 0 & 0 & 0 & 0 & 0 & 0 & 6360\\
0 & $-$ & 53 & 0 & 0 & 0 & 0 & 0 & 0 & 6360\\
1 & + & 52 & 0 & 0 & 0 & 0 & 0 & 0 & 6240\\
1 & $-$ & 52 & 0 & 0 & 0 & 0 & 0 & 0 & 6240\\
2 & + & 49 & 0 & 0 & 0 & 0 & 0 & 0 & 5880\\
2 & $-$ & 49 & 0 & 0 & 0 & 0 & 0 & 0 & 5880\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 6360, realized by the word $3468291AB75$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 1696 & 736 & 816 & 7,7\\
3 & 12879 & 8019 & 8370 & 7,7\\
4 & 54272 & 38912 & 39936 & 7,7\\
5 & 165625 & 128125 & 130125 & 7,7\\
8 & 1736704 & 1490944 & 1499136 & 7,7\\
10 & 5300000 & 4700000 & 4716000 & 7,7\\
20 & 169600000 & 160000000 & 160128000 & 7,7\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $3468291AB75$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 7. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (736,7283,23610,34710,24000,6360).
\]
\end{prop}

There are 21 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
7,7 & 2 & 0 & 0 & 0 & 0 & 0\\
7,11 & 1 & 128 & 304 & 288 & 96 & 0\\
5,7 & 2 & 80 & 271 & 402 & 276 & 72\\
5,11 & 2 & 176 & 499 & 618 & 348 & 72\\
4,7 & 2 & 160 & 515 & 730 & 480 & 120\\
5,5 & 2 & 96 & 390 & 660 & 504 & 144\\
5,10 & 1 & 200 & 637 & 894 & 582 & 144\\
4,5 & 2 & 248 & 805 & 1150 & 762 & 192\\
3,7 & 2 & 224 & 775 & 1170 & 816 & 216\\
1,7 & 4 & 232 & 794 & 1188 & 822 & 216\\
1,11 & 6 & 256 & 851 & 1242 & 840 & 216\\
4,4 & 1 & 160 & 650 & 1100 & 840 & 240\\
1,10 & 4 & 264 & 951 & 1482 & 1062 & 288\\
1,5 & 4 & 272 & 970 & 1500 & 1068 & 288\\
3,5 & 4 & 280 & 989 & 1518 & 1074 & 288\\
3,4 & 2 & 264 & 1005 & 1630 & 1206 & 336\\
1,4 & 4 & 304 & 1100 & 1720 & 1236 & 336\\
1,1 & 8 & 288 & 1170 & 1980 & 1512 & 432\\\bottomrule\end{tabular}\end{center}\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
3,6 & 1 & 328 & 1265 & 2070 & 1542 & 432\\
1,3 & 8 & 344 & 1303 & 2106 & 1554 & 432\\
1,8 & 4 & 352 & 1322 & 2124 & 1560 & 432\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 24513}\label{t24513}\markright{\normalfont\small\color{ink}Pattern 24513\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $24513$ at length eleven,
\[
       (M_0,M_1,M_2)=(82,40,11).
\]
Exactly 2 permutations attain $M_2$. Among these the greatest initial count is 77. It is attained by $3579AB12468$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 5 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 11.

The symmetry class is
\[
 24513,\quad 25143,\quad 31542,\quad 32514,\quad 34152,\quad 35124,\quad 41523,\quad 42153 .
\]

The maximal consecutive monotone runs with consecutive ranks are $2$, $45$, $1$, $3$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

For example, the run $45$ can be read inside a single increasing block. The entries outside this run must then use blocks with precisely the order relations obtained by contracting it to one rank.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 3412\\
2 & 4 & 2413\\
3 & 5 & 2413\\
4 & 1 & 1342\\
5 & 3 & 2341\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,3,7,9 of the permutation $3579AB12468$ have values 3,5,7,1,4. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=3579AB12468$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,52){\color{accent}\circle*{8}}\put(47,78){\color{accent}\circle*{8}}\put(67,104){\color{accent}\circle*{8}}\put(87,130){\color{black!50}\circle*{4}}\put(107,143){\color{black!50}\circle*{4}}\put(127,156){\color{black!50}\circle*{4}}\put(147,26){\color{accent}\circle*{8}}\put(167,39){\color{black!50}\circle*{4}}\put(187,65){\color{accent}\circle*{8}}\put(207,91){\color{black!50}\circle*{4}}\put(227,117){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 3 & 5 & 7 & 9 & A & B & 1 & 2 & 4 & 6 & 8\\
$a_i$ & 38 & 35 & 35 & 41 & 41 & 41 & 31 & 31 & 32 & 33 & 27\\
Left & 39 & 42 & 42 & 36 & 36 & 36 & 46 & 46 & 45 & 44 & 50\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 462. The worst single deletion leaves 36 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 12 & 18 & 16 & 16 & 16 & 27 & 27 & 27 & 18 & 18\\
2 &  & 18 & 18 & 18 & 18 & 24 & 24 & 27 & 27 & 24\\
3 &  &  & 16 & 16 & 16 & 24 & 24 & 24 & 27 & 27\\
4 &  &  &  & 11 & 11 & 21 & 21 & 19 & 20 & 27\\
5 &  &  &  &  & 11 & 21 & 21 & 19 & 20 & 27\\
6 &  &  &  &  &  & 21 & 21 & 19 & 20 & 27\\
7 &  &  &  &  &  &  & 15 & 24 & 25 & 28\\
8 &  &  &  &  &  &  &  & 24 & 25 & 28\\
9 &  &  &  &  &  &  &  &  & 18 & 24\\
10 &  &  &  &  &  &  &  &  &  & 20\\\bottomrule\end{tabular}\end{center}
The least entry is 11, attained by 3 pairs. For example deleting positions 4 and 5 kills 41 and 41 copies respectively, with 16 counted in both lists. Thus
\[
                77-41-41+16=11 .
\]
The pair array has sum 1155. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 77/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(11,3)$\quad $(12,1)$\quad $(15,1)$\quad $(16,6)$\\$(18,8)$\quad $(19,3)$\quad $(20,4)$\quad $(21,6)$\\$(24,9)$\quad $(25,2)$\quad $(27,10)$\quad $(28,2)$\end{center}
The variance is $1226/55$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 82/11\rfloor=44$ and $\lfloor15\cdot 82/55\rfloor=22$ once the ordinary maximum has been computed. The respective differences from the true optima are 4 and 11. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 3 & 1 & 0 & 720 & 0 & 720\\
7 & 6 & 8 & 1 & 1 & 0 & 5040\\
8 & 15 & 1 & 3 & 2 & 0 & 40320\\
9 & 28 & 1 & 9 & 2 & 1 & 1\\
10 & 50 & 2 & 24 & 8 & 3 & 3\\
11 & 82 & 4 & 40 & 8 & 11 & 2\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 9. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 24513 & 24513 & 24513\\
6 & 245613 & 245613 & 245613\\
7 & 2467135 & 2467135 & 2356714\\
8 & 24678135 & 24678135 & 24678135\\
9 & 246789135 & 357891246 & 246891357\\
10 & 35789A1246 & 34789A1256 & 24689A1357\\
11 & 34689AB1257 & 34789AB1256 & 3579AB12468\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
82 & 0 & 4 & 34689AB1257\\
81 & 6 & 1 & 24689AB1357\\
77 & 11 & 2 & 3579AB12468\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 77 the guarantee is 11. Raising the floor by one reduces the guarantee immediately to 6.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
68 & 56 & 32 & 4 & 9 & 2 & 2579AB13468\\
69 & 17 & 31 & 10 & 7 & 2 & 5379AB12468\\
70 & 38 & 30 & 4 & 0 & 38 & 235789AB146\\
71 & 19 & 33 & 2 & 9 & 2 & 3579AB12648\\
72 & 126 & 36 & 108 & 6 & 10 & 24679AB1358\\
73 & 8 & 27 & 8 & 0 & 8 & 35789BA1246\\
74 & 12 & 35 & 2 & 9 & 2 & 3579AB12486\\
75 & 5 & 24 & 2 & 0 & 5 & 24589AB1367\\
76 & 11 & 36 & 4 & 6 & 1 & 42689AB1357\\
77 & 2 & 36 & 2 & 11 & 2 & 3579AB12468\\
78 & 2 & 30 & 2 & 0 & 2 & 35689AB1247\\
80 & 14 & 40 & 8 & 0 & 14 & 34789AB1256\\
81 & 1 & 28 & 1 & 6 & 1 & 24689AB1357\\
82 & 4 & 36 & 4 & 0 & 4 & 34689AB1257\\\bottomrule\end{tabular}\end{center}
There are 82 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 50 & 24 & 3 & 3 & B24689A1357\\
2 & 50 & 24 & 3 & 3 & 2B4689A1357\\
3 & 52 & 24 & 3 & 14 & 24B6891A357\\
4 & 59 & 24 & 4 & 10 & 357B9A12468\\
5 & 68 & 32 & 5 & 2 & 358AB247916\\
6 & 80 & 36 & 11 & 2 & 3579AB12468\\
7 & 82 & 40 & 7 & 5 & 2579A4B1368\\
8 & 71 & 27 & 6 & 3 & 24689A1B357\\
9 & 54 & 24 & 6 & 1 & 24689A13B57\\
10 & 50 & 24 & 3 & 3 & 24689A135B7\\
11 & 50 & 24 & 3 & 3 & 24689A1357B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 6. The loss from requiring the least favorable position is 8. To see the role of the target maximum, note that its position in $24513$ is 3. If an occurrence uses the host maximum, it must therefore use 2 earlier and 2 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{2}\binom{11-i}{2}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 82 & 40 & 11 & 1 & 3579AB12468\\
2 & 82 & 40 & 11 & 1 & 3579AB21468\\
3 & 82 & 40 & 9 & 2 & 3579AB21486\\
4 & 80 & 40 & 7 & 1 & 5379AB21486\\
5 & 72 & 36 & 3 & 3 & 468AB321975\\
6 & 64 & 32 & 1 & 5 & 628A4B51973\\
7 & 48 & 24 & 0 & 2203488 & 123BA987654\\
8 & 0 & 0 & 0 & 152637 & 12BA9876543\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 1. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 1 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $1\le d\le 7$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 82 & 48 & 0 & 0 & 0 & 0 & 0 & 12720\\
0 & $-$ & 82 & 0 & 0 & 0 & 0 & 0 & 0 & 9840\\
1 & + & 80 & 40 & 0 & 0 & 0 & 0 & 0 & 12000\\
1 & $-$ & 80 & 0 & 0 & 0 & 0 & 0 & 0 & 9600\\
2 & + & 77 & 57 & 0 & 0 & 0 & 0 & 0 & 12660\\
2 & $-$ & 77 & 0 & 0 & 0 & 0 & 0 & 0 & 9240\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 12720, realized by the word $34689AB1257$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 3008 & 1344 & 1448 & 10,10\\
3 & 23814 & 15066 & 15480 & 10,10\\
4 & 102400 & 74240 & 75360 & 10,10\\
5 & 316250 & 246750 & 249200 & 10,10\\
8 & 3375104 & 2912256 & 2925440 & 10,10\\
10 & 10360000 & 9224000 & 9253800 & 10,10\\
20 & 335360000 & 316992000 & 317391200 & 10,10\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $34689AB1257$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 10. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (1344,13722,45452,67884,47520,12720).
\]
\end{prop}

There are 21 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
10,10 & 1 & 0 & 0 & 0 & 0 & 0\\
10,11 & 1 & 104 & 310 & 396 & 228 & 48\\
11,11 & 1 & 96 & 336 & 512 & 360 & 96\\
8,10 & 2 & 316 & 1016 & 1412 & 900 & 216\\
4,10 & 4 & 324 & 1062 & 1504 & 978 & 240\\
8,11 & 2 & 352 & 1160 & 1648 & 1074 & 264\\
4,11 & 4 & 396 & 1296 & 1828 & 1182 & 288\\
3,10 & 1 & 408 & 1374 & 1996 & 1332 & 336\\
3,11 & 1 & 424 & 1466 & 2180 & 1488 & 384\\
1,10 & 2 & 428 & 1498 & 2256 & 1560 & 408\\
8,8 & 3 & 272 & 1132 & 1944 & 1500 & 432\\
1,11 & 2 & 408 & 1500 & 2352 & 1686 & 456\\
4,8 & 8 & 444 & 1590 & 2440 & 1716 & 456\\
4,4 & 10 & 392 & 1471 & 2362 & 1734 & 480\\
3,8 & 2 & 472 & 1760 & 2792 & 2022 & 552\\
3,4 & 4 & 476 & 1792 & 2868 & 2094 & 576\\
1,8 & 4 & 530 & 1981 & 3148 & 2283 & 624\\
1,4 & 8 & 528 & 2001 & 3214 & 2352 & 648\\\bottomrule\end{tabular}\end{center}\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
3,3 & 1 & 448 & 1820 & 3080 & 2352 & 672\\
1,3 & 2 & 528 & 2100 & 3496 & 2634 & 744\\
1,1 & 3 & 496 & 2096 & 3632 & 2820 & 816\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\clearpage\section{Pattern 25314}\label{t25314}\markright{\normalfont\small\color{ink}Pattern 25314\hfill J.\ Wong\hspace{1em}}
\begin{prop}
For pattern $25314$ at length eleven,
\[
       (M_0,M_1,M_2)=(48,24,4).
\]
Exactly 6 permutations attain $M_2$. Among these the greatest initial count is 34. It is attained by $258B963147A$.
\end{prop}

Moving from an ordinary maximizer to an optimal design against two erasures costs at least 14 initial occurrences. Even the best ordinary maximizer loses every copy against a worst pair, a shortfall of 4.

The symmetry class is
\[
 25314,\quad 41352 .
\]

The maximal consecutive monotone runs with consecutive ranks are $2$, $5$, $3$, $1$, $4$. The rule is to cut at every adjacent difference of absolute value greater than one. Two successive unit differences cannot have opposite signs, since that would repeat a rank.

No two consecutive positions have consecutive ranks. In every monotone inflation each occurrence therefore chooses five different blocks. Both orientations of the blocks give identical counts.

The following profile records all order types of the four-entry subsequences obtained by removing a target entry. It will also identify which substitution of a two-point block can work. A deletion means omitting a specified position, even when two rows give the same answer.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrr@{}}\toprule Position & Value & Four ranks left\\\midrule
1 & 2 & 4213\\
2 & 5 & 2314\\
3 & 3 & 2413\\
4 & 1 & 1423\\
5 & 4 & 2431\\\bottomrule\end{tabular}\end{center}

\subsection{Deletion certificate}
For example the entries in positions 1,2,7,8,9 of the permutation $258B963147A$ have values 2,5,3,1,4. Ranking them from smallest to largest gives $\tau$.

Consider the host $p=258B963147A$. Its plot is shown with the indicated example occurrence highlighted.
\begin{center}\setlength{\unitlength}{1pt}\begin{picture}(240,164)\color{ink}\linethickness{0.25pt}\put(27,12){\makebox(0,0){\scriptsize 1}}\put(10,26){\makebox(0,0){\scriptsize 1}}\put(22,26){\color{black!17}\line(1,0){211}}\put(47,12){\makebox(0,0){\scriptsize 2}}\put(10,39){\makebox(0,0){\scriptsize 2}}\put(22,39){\color{black!17}\line(1,0){211}}\put(67,12){\makebox(0,0){\scriptsize 3}}\put(10,52){\makebox(0,0){\scriptsize 3}}\put(22,52){\color{black!17}\line(1,0){211}}\put(87,12){\makebox(0,0){\scriptsize 4}}\put(10,65){\makebox(0,0){\scriptsize 4}}\put(22,65){\color{black!17}\line(1,0){211}}\put(107,12){\makebox(0,0){\scriptsize 5}}\put(10,78){\makebox(0,0){\scriptsize 5}}\put(22,78){\color{black!17}\line(1,0){211}}\put(127,12){\makebox(0,0){\scriptsize 6}}\put(10,91){\makebox(0,0){\scriptsize 6}}\put(22,91){\color{black!17}\line(1,0){211}}\put(147,12){\makebox(0,0){\scriptsize 7}}\put(10,104){\makebox(0,0){\scriptsize 7}}\put(22,104){\color{black!17}\line(1,0){211}}\put(167,12){\makebox(0,0){\scriptsize 8}}\put(10,117){\makebox(0,0){\scriptsize 8}}\put(22,117){\color{black!17}\line(1,0){211}}\put(187,12){\makebox(0,0){\scriptsize 9}}\put(10,130){\makebox(0,0){\scriptsize 9}}\put(22,130){\color{black!17}\line(1,0){211}}\put(207,12){\makebox(0,0){\scriptsize 10}}\put(10,143){\makebox(0,0){\scriptsize 10}}\put(22,143){\color{black!17}\line(1,0){211}}\put(227,12){\makebox(0,0){\scriptsize 11}}\put(10,156){\makebox(0,0){\scriptsize 11}}\put(22,156){\color{black!17}\line(1,0){211}}\put(27,39){\color{accent}\circle*{8}}\put(47,78){\color{accent}\circle*{8}}\put(67,117){\color{black!50}\circle*{4}}\put(87,156){\color{black!50}\circle*{4}}\put(107,130){\color{black!50}\circle*{4}}\put(127,91){\color{black!50}\circle*{4}}\put(147,52){\color{accent}\circle*{8}}\put(167,26){\color{accent}\circle*{8}}\put(187,65){\color{accent}\circle*{8}}\put(207,104){\color{black!50}\circle*{4}}\put(227,143){\color{black!50}\circle*{4}}\end{picture}\end{center}

The following table gives the input for single deletions.
\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrrrr@{}}\toprule $i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
$p_i$ & 2 & 5 & 8 & B & 9 & 6 & 3 & 1 & 4 & 7 & A\\
$a_i$ & 14 & 16 & 11 & 20 & 15 & 18 & 15 & 20 & 11 & 16 & 14\\
Left & 20 & 18 & 23 & 14 & 19 & 16 & 19 & 14 & 23 & 18 & 20\\\bottomrule\end{tabular}\end{center}
The column of remaining counts sums to 204. The worst single deletion leaves 14 copies in this particular host. For two deletions the upper triangle below records the number remaining, with row and column indexed by the two original positions.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrrrrrr@{}}\toprule $i$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\\midrule
1 & 5 & 12 & 6 & 9 & 7 & 14 & 14 & 14 & 10 & 9\\
2 &  & 10 & 7 & 9 & 12 & 9 & 4 & 13 & 11 & 10\\
3 &  &  & 8 & 13 & 10 & 12 & 8 & 15 & 13 & 14\\
4 &  &  &  & 8 & 5 & 6 & 4 & 8 & 4 & 14\\
5 &  &  &  &  & 6 & 9 & 6 & 12 & 9 & 14\\
6 &  &  &  &  &  & 6 & 5 & 10 & 12 & 7\\
7 &  &  &  &  &  &  & 8 & 13 & 9 & 9\\
8 &  &  &  &  &  &  &  & 8 & 7 & 6\\
9 &  &  &  &  &  &  &  &  & 10 & 12\\
10 &  &  &  &  &  &  &  &  &  & 5\\\bottomrule\end{tabular}\end{center}
The least entry is 4, attained by 3 pairs. For example deleting positions 2 and 8 kills 16 and 20 copies respectively, with 6 counted in both lists. Thus
\[
                34-16-20+6=4 .
\]
The pair array has sum 510. One may check it without finding intersections by counting the five-point subsequences in each of the 55 nine-point cards directly. A second check is that an occurrence avoids exactly $\binom{6}{2}=15$ pairs of positions.

\lead{Variation under a uniform attack}
If the deleted pair is sampled uniformly instead, the expected surviving count is $15\cdot 34/55$. The distribution is given by the following grouped counts. Each entry has the form (survivors, number of pairs).
\begin{center}\small $(4,3)$\quad $(5,4)$\quad $(6,6)$\quad $(7,4)$\\$(8,6)$\quad $(9,8)$\quad $(10,6)$\quad $(11,1)$\\$(12,6)$\quad $(13,4)$\quad $(14,6)$\quad $(15,1)$\end{center}
The variance is $5774/605$. This follows by weighting squared entries by the displayed multiplicities, dividing by 55 and subtracting the square of the mean. The minimum, unlike the variance, is sensitive to even one unusually destructive pair.

At length eleven Lemma~\ref{ave} yields upper bounds $\lfloor 6\cdot 48/11\rfloor=26$ and $\lfloor15\cdot 48/55\rfloor=13$ once the ordinary maximum has been computed. The respective differences from the true optima are 2 and 9. The averaging calculation alone leaves room for a stronger guarantee than the census permits.

\subsection{Finite optima and multiplicities}

The following table gives each maximum followed by its number of optimizing permutations. A zero maximum makes every permutation an optimizer.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $n$ & $M_0$ & Number & $M_1$ & Number & $M_2$ & Number\\\midrule
5 & 1 & 1 & 0 & 120 & 0 & 120\\
6 & 2 & 10 & 0 & 720 & 0 & 720\\
7 & 4 & 48 & 0 & 5040 & 0 & 5040\\
8 & 8 & 114 & 2 & 2 & 0 & 40320\\
9 & 16 & 112 & 4 & 48 & 0 & 362880\\
10 & 32 & 32 & 16 & 32 & 1 & 24\\
11 & 48 & 608 & 24 & 608 & 4 & 6\\\bottomrule\end{tabular}\end{center}
For the two-deletion column the first positive order is 10. A selection of optimal hosts appears next. Ties for a deletion objective are resolved by preferring larger initial count and then lexicographically smaller words.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule $n$ & Initial & One deletion & Two deletions\\\midrule
5 & 25314 & 25314 & 25314\\
6 & 236415 & 236415 & 236415\\
7 & 2367415 & 2367415 & 2367415\\
8 & 25863147 & 25863147 & 23784156\\
9 & 248953167 & 248953167 & 238945167\\
10 & 349A561278 & 349A561278 & 2596A31748\\
11 & 345AB671289 & 345AB671289 & 258B963147A\\\bottomrule\end{tabular}\end{center}

\subsection{Initial count constraints}
Scanning from the largest $m$ downwards, keep only the strict records. Equal values are resolved in favor of the larger initial count. The following table lists all the records for two deletions.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrr@{}}\toprule Initial & Guaranteed & Number & Example\\\midrule
48 & 0 & 608 & 345AB671289\\
39 & 3 & 16 & 25A6B731489\\
34 & 4 & 2 & 258B963147A\\\bottomrule\end{tabular}\end{center}
For a floor $h$ use the row of smallest displayed initial count at least $h$. This works because every omitted group has a weakly better group at a larger count. In particular at the floor 34 the guarantee is 4. Raising the floor by one reduces the guarantee immediately to 3.

The next table gives the 14 largest attainable initial counts. Here $N$ counts all hosts at that initial count, $b_1,b_2$ are the two best guarantees and $N_1,N_2$ count those attaining them separately. The last column gives one maximizer of the two-deletion score within the row.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule $m$ & $N$ & $b_1$ & $N_1$ & $b_2$ & $N_2$ & Example\\\midrule
33 & 5552 & 13 & 20 & 3 & 12 & 258B96314A7\\
34 & 6434 & 14 & 2 & 4 & 2 & 258B963147A\\
35 & 1928 & 14 & 32 & 3 & 8 & 25A6B731948\\
36 & 13312 & 16 & 128 & 3 & 16 & 248B953167A\\
37 & 392 & 15 & 8 & 3 & 16 & 256AB731849\\
38 & 1608 & 16 & 208 & 3 & 8 & 25A6B731849\\
39 & 384 & 16 & 80 & 3 & 16 & 25A6B731489\\
40 & 2704 & 16 & 1168 & 0 & 2704 & 235AB674189\\
41 & 96 & 16 & 32 & 0 & 96 & 24AB8563179\\
42 & 832 & 14 & 64 & 0 & 832 & 249AB563178\\
44 & 640 & 20 & 192 & 0 & 640 & 245AB673189\\
45 & 32 & 20 & 32 & 0 & 32 & 34A5B617289\\
46 & 64 & 22 & 64 & 0 & 64 & 34A6B751289\\
48 & 608 & 24 & 608 & 0 & 608 & 345AB671289\\\bottomrule\end{tabular}\end{center}
There are 47 attainable initial counts altogether, including zero. The full list in \texttt{anc/scores.tsv} permits any other floor to be checked. Multiplicities across the two objectives need not refer to the same permutations, which is why the last column specifies a host for just one of them.

\subsection{Two constrained optimizations}

\lead{Location of the largest entry}
Prescribe $p_i=11$ before selecting the host. This partitions the feasible set into eleven equal parts of size $10!$. The three columns of maxima refer to zero, one and two deletions. The final two columns give the number of two-deletion optimizers in the part and the first one in lexicographic order.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $i$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
1 & 32 & 16 & 1 & 24 & B2596A31748\\
2 & 44 & 16 & 4 & 1 & 4B53A629718\\
3 & 48 & 24 & 4 & 4 & 36B72A84159\\
4 & 48 & 24 & 4 & 1 & 258B963147A\\
5 & 48 & 24 & 3 & 9 & 256AB731849\\
6 & 44 & 16 & 3 & 1 & 37A42B85169\\
7 & 36 & 16 & 2 & 36 & 26A741B5839\\
8 & 33 & 16 & 2 & 7 & 26A7315B849\\
9 & 32 & 16 & 1 & 24 & 2596A317B48\\
10 & 32 & 16 & 1 & 24 & 2596A3174B8\\
11 & 32 & 16 & 1 & 24 & 2596A31748B\\\bottomrule\end{tabular}\end{center}
For two deletions the set of optimal positions is 2, 3, 4. The loss from requiring the least favorable position is 3. To see the role of the target maximum, note that its position in $25314$ is 2. If an occurrence uses the host maximum, it must therefore use 1 earlier and 3 later entries. The maximum can participate in at most
\[
                 \binom{i-1}{1}\binom{11-i}{3}
\]
copies. This can rule out a large contribution from that entry, even though copies omitting it remain possible.

\lead{Descent budget}
A descent is an adjacent pair $p_i>p_{i+1}$. In the table $d$ is the exact number of descents, measured before any attack. The remaining columns have the same meaning as above.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrr@{}}\toprule $d$ & $M_0$ & $M_1$ & $M_2$ & Number & Example\\\midrule
0 & 0 & 0 & 0 & 1 & 123456789AB\\
1 & 0 & 0 & 0 & 2036 & 123456789BA\\
2 & 48 & 24 & 1 & 1 & 258B369147A\\
3 & 48 & 24 & 2 & 24 & 247AB538169\\
4 & 48 & 24 & 4 & 1 & 258B963147A\\
5 & 48 & 24 & 4 & 4 & 36B72A84159\\
6 & 48 & 24 & 4 & 1 & 4B53A629718\\
7 & 48 & 24 & 3 & 6 & 4B52A863197\\
8 & 48 & 24 & 1 & 4 & 742B9631A85\\
9 & 0 & 0 & 0 & 2036 & 1BA98765432\\
10 & 0 & 0 & 0 & 1 & BA987654321\\\bottomrule\end{tabular}\end{center}
The smallest descent budget allowing the unrestricted two-deletion score is 4. Maximizing over the rows with index at most a given budget proves this assertion. The target itself has 2 descents. Every descending comparison in a subsequence requires a descent in the corresponding gap of the host. Such gaps have disjoint edges. Applying the same observation to ascents shows that only rows with $2\le d\le 8$ can have positive initial count. These restrictions give a check on the extreme rows that does not use deletion scoring.

\subsection{Uniform block constructions}
For two erasures and $m\ge2$ the minimization has just $11+\binom{11}2=66$ candidates. The following table uses three base hosts chosen for the three objectives at eleven. The label $j$ specifies the column of the earlier witness table, and the sign specifies the common internal order. Equal hosts are retained when one permutation plays multiple roles.

\begin{center}\footnotesize\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}rrrrrrrrrr@{}}\toprule $j$ & Sign & 11111 & 2111 & 221 & 311 & 32 & 41 & 5 & $L$\\\midrule
0 & + & 48 & 0 & 0 & 0 & 0 & 0 & 0 & 5760\\
0 & $-$ & 48 & 0 & 0 & 0 & 0 & 0 & 0 & 5760\\
1 & + & 48 & 0 & 0 & 0 & 0 & 0 & 0 & 5760\\
1 & $-$ & 48 & 0 & 0 & 0 & 0 & 0 & 0 & 5760\\
2 & + & 34 & 0 & 0 & 0 & 0 & 0 & 0 & 4080\\
2 & $-$ & 34 & 0 & 0 & 0 & 0 & 0 & 0 & 4080\\\bottomrule\end{tabular}\end{center}

Among the six rows a largest $L$ is 5760, realized by the word $345AB671289$ with increasing blocks. The following measurements concern this row. The columns give the untouched count, the worst counts for both deletions in the same block or in different blocks, and one pair of block indices attaining the overall minimum. Equal indices indicate two losses in the same block.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrr@{}}\toprule $m$ & Untouched & Same & Different & Blocks\\\midrule
2 & 1536 & 768 & 768 & 4,4\\
3 & 11664 & 7776 & 7776 & 4,4\\
4 & 49152 & 36864 & 36864 & 4,4\\
5 & 150000 & 120000 & 120000 & 4,4\\
8 & 1572864 & 1376256 & 1376256 & 4,4\\
10 & 4800000 & 4320000 & 4320000 & 4,4\\
20 & 153600000 & 145920000 & 145920000 & 4,4\\\bottomrule\end{tabular}\end{center}

\subsection{A worst attack valid at every scale}

\begin{prop}
For the word $345AB671289$ with increasing blocks of size $m\ge2$, a worst pair of erasures always takes both entries in block 4. In particular with $z=m-2$ the exact guarantee for this host is
\[
                   \sum_{j=0}^5 b_j\binom zj,\qquad
\]
where the six coefficients in order are
\[
                 (768,7008,22080,31968,21888,5760).
\]
\end{prop}

There are 4 different polynomials among the 66 attacks. The table gives one representative pair per polynomial, the number $N$ of pairs yielding it, and the differences of its first five coefficients from the claimed minimum. All leading coefficients agree because subtracting fixed block losses leaves the leading term unchanged. The multiplicities sum to 66.
\begin{center}\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rrrrrrr@{}}\toprule Blocks & $N$ & $d_0$ & $d_1$ & $d_2$ & $d_3$ & $d_4$\\\midrule
4,4 & 12 & 0 & 0 & 0 & 0 & 0\\
4,6 & 24 & 96 & 228 & 216 & 72 & 0\\
1,4 & 24 & 192 & 672 & 1024 & 720 & 192\\
1,1 & 6 & 256 & 1040 & 1760 & 1344 & 384\\\bottomrule\end{tabular}\end{center}

The zero row proves attainment. Nonnegativity of the remaining entries proves minimality by the forward difference argument. The full calculation is in \texttt{scales.py} for this target.

\end{document}